\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm,headheight=15pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage{array,booktabs,xcolor,fancyhdr,needspace}
\definecolor{ink}{HTML}{173B5D}
\definecolor{action}{HTML}{00685F}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=action,bookmarksnumbered=true]{hyperref}
\hypersetup{pdfauthor={Yangcheng Li},pdftitle={A Sharp Rank-Four Threshold for Quantum Reconstruction with a Fixed Probe},pdfsubject={Purifiable marginals, reversible symmetry and finite preparation lists},pdfdisplaydoctitle=true}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\lin}{\operatorname{span}}
\newcommand{\Herm}{\operatorname{Herm}}
\newcommand{\CP}{\operatorname{CP}}

\newcommand{\cQ}{\mathcal Q}
\newcommand{\cM}{\mathcal M}
\newcommand{\cN}{\mathcal N}

\newcommand{\fg}{\mathfrak g}
\newcommand{\fk}{\mathfrak k}
\newcommand{\fl}{\mathfrak l}
\newcommand{\fs}{\mathfrak s}
\newcommand{\ft}{\mathfrak t}
\newcommand{\End}{\operatorname{End}}

\newcommand{\im}{\operatorname{im}}
\newcommand{\ext}{\operatorname{ext}}

\newcommand{\HH}{\mathcal H}
\title{\vspace{-1.6em}\bfseries A Sharp Rank-Four Threshold for Quantum\\[.17em] Reconstruction with a Fixed Probe}
\author{Yangcheng Li\\[.3em]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou, China\\[.15em]
\small Correspondence\enspace\href{mailto:liyc@m.scnu.edu.cn}{\texttt{liyc@m.scnu.edu.cn}}}
\date{}
\begin{document}
\maketitle
\thispagestyle{plain}
\vspace{-1.2em}
\begin{abstract}
How much of a state space must occur as marginals of pure states to determine quantum theory?
In a finite-dimensional causal operational theory with local equivalence and pure-state
transitivity of the reversible closures, we prove that it suffices to exclude nonzero
complex homogeneous quadratic identities of rank at most four on these marginals, on every system.
It even suffices to test real forms of signature $(2,2)$.
The conclusion is compatible complex matrix state spaces and the full closed cones of
completely positive maps. A theory of two quantum factors restricted to separable states
passes every test through rank three and fails reconstruction. An equivalent criterion uses one fixed
probe type and a two-by-two determinant of local scores. It applies to arbitrary auxiliary
systems and requires no infinite orbit hypothesis. We give sharp preparation counts
for complex scores and an explicit five-state construction for two qubits.
With one prescribed probe marginal, pure preparations can witness all
determinants exactly when this marginal is full rank and the retained
Hilbert space has larger dimension than the probe. Two separate tests
also allow equal dimensions with a nonuniform full-rank marginal.
Ordinary comparison on two copies additionally gives every finite
quantum instrument at its prescribed probabilities.
\end{abstract}

\section{What a probe can detect}\label{intro}
Suppose an experimenter can prepare pure states of a larger system and discard part of it.
One way to guarantee a rich supply of marginals is to ask that every state can be
approximated this way. We ask how much of this requirement can be replaced by
nonvanishing tests. A particularly simple test compares two scores on a system $A$,
first without a weight and then weighted by an outcome on a probe $D$.
If the resulting two rows of numbers are independent, the probe has changed their
relative values.

The determinant of this table is quadratic in the joint state. Four independent linear
coordinates enter it, even when the state space is very large. We show that four is
the exact threshold for a reconstruction criterion based on the rank of quadratic
identities. The probe can be chosen once for the whole theory. The quantifier fixes a type, allowing the joint
state and the probe marginal to vary. We also ask what happens when
the probe marginal is held fixed.

\subsection{Operational setting}\label{setting}
We use finite-dimensional causal operational theories as in \cite[Appendix~A]{nak}.
The states of a system $A$ span a real vector space $V_A$. They form a closed,
pointed, generating cone $C_A$ with compact normalized base
$\Omega_A=\{r\in C_A:u_A r=1\}$ and unique deterministic effect $u_A$.
All normalized states are available preparations, also on composite systems.
The pure states are the extreme points of $\Omega_A$. An instrument is a finite
experiment whose outcomes are events. Each event acts by a positive linear map,
the sum of the branches is a channel, and an effect is an event with trivial output.
The normalization of a branch output is its probability on a normalized input.

We assume separating effects, a trivial system, sequential and parallel composition,
independent preparations, reversible permutations and regroupings of systems,
discarding, classical conditioning, coarse-graining and finite randomization with
arbitrary probabilities. Parallel composition is bilinear on events and satisfies
interchange, with $u_{AB}=u_A\otimes u_B$ and probability factorization on
independent trials. Events agree operationally if they agree in all circuits,
including on extensions. Some system has two perfectly distinguishable states,
meaning a binary test is certain on one and impossible on the other.
All types and their finite composites are included throughout. A type
is nontrivial when its state span has dimension greater than one.
We do not assume the availability of a system of every matrix size.

We make two standing assumptions.
\begin{enumerate}
\item \emph{Local equivalence.} Channels with the same probabilities on all isolated
state--effect pairs agree operationally.
\item \emph{Pure-state transitivity.} For each $A$, the closure $R_A$ of the group of
physical reversible channels acts transitively on the pure states of $A$.
A physical reversible has a physical channel inverse.
\end{enumerate}
Closures of maps are taken in finite-dimensional linear coordinates. Base
automorphisms form a compact group, since images and inverse images of a normalized
basis are bounded and limits of inverse pairs are inverse pairs. In particular
the pure states form a compact orbit. Averaging that orbit gives the unique invariant
normalized state $m_A$. Indeed Haar averaging is constant on the orbit, which spans
the base by convex combinations. The centroid of the base is also invariant, so
$m_A$ is interior.

\paragraph{Tensor coordinates.}
We recall the short argument of \cite[Appendix~B.1]{nak} and \cite[Lemmas~3--4]{dense}.
Randomize finitely many binary tests, retaining their labels, to get a spanning
measurement $(f_i)$. For an interior state $\omega$ choose $y_i\in\ker u_A$ with
$I-\omega u_A=\sum_i y_i f_i$. For small $t>0$, the channel measuring $(f_i)$
and preparing $\omega+t y_i$ agrees in isolation with $tI+(1-t)\omega u_A$.
Apply local equivalence on a joint input $z$ and cancel to obtain
\[
 z=\omega\otimes z_B+\sum_i y_i\otimes(f_i\otimes\id_B)z .
\]
Products span and product effects separate the algebraic tensor product.
Hence $V_{AB}=V_A\otimes_{\R} V_B$ and each event acts on extensions by tensoring
with the identity. If a marginal is pure, every positive-weight conditional
state there is the same after normalization. Spanning of the tests forces a
product. Taking marginals in a decomposition then proves purity of pure products.
Independent local averaging takes all normalized products to
$m_A\otimes m_B$. By spanning it has this value on every joint state,
and it fixes $m_{AB}$. Thus $m_{AB}=m_A\otimes m_B$.

\subsection{Marginals, ranks and scores}
Write
\[
 \begin{aligned}
 \cM_A&=\bigcup_B\{(\id_A\otimes u_B)\psi:\psi\in\ext\Omega_{AB}\},\\
 \cQ(A,B)&=\overline{\{\lambda M:\lambda\ge0,\ M:A\to B\text{ an actual event}\}} .
 \end{aligned}
\]
The auxiliary $B$ in $\cM_A$ can depend on the state. The trivial auxiliary
includes all pure states of $A$. Randomization makes the rescaled set of events
convex. Its closure is stable under composition and tensor products by continuity.

For a homogeneous quadratic polynomial $q$ use the symmetric polarization
$B_q(v,w)=(q(v+w)-q(v)-q(w))/2$. The rank of $q$ is the matrix rank of $B_q$.
Complex polynomials are evaluated on the same real preparations, with rank
computed over $\C$ after complexification. For a real form the signature lists
the positive and negative indices, omitting zero eigenvalues. None of these
ranks refers to the rank of a density matrix.

A \emph{row} is a linear score, a linear combination of probabilities.
Any real row can be measured up to scale as the mean of a signed bit. Expand
it in binary outcomes, choose one term with probability proportional to the
absolute coefficient, return its sign on success and an independent fair sign
on failure. Two rows may be measured on separate trials. Complex rows are
pairs of real scores.

Fix a probe type $D$ with $\dim V_D>1$. For independent real rows $a,b$ on $A$
and $c\notin\R u_D$ on $D$ define
\begin{equation}\label{dettest}
 L_{a,b,c}(z)=
 \det\begin{pmatrix}
 (a\otimes u_D)z & (b\otimes u_D)z\\
 (a\otimes c)z   & (b\otimes c)z
 \end{pmatrix}.
\end{equation}
The four coordinate rows are independent. In these coordinates the polynomial
is $x_1x_4-x_2x_3$, of rank four and signature $(2,2)$. Replacing $c$ by
$\alpha c+\beta u_D$ multiplies the determinant by $\alpha$, so a binary outcome
suffices on the probe after shifting and scaling.

We also use two separate tests. Call a row centered if it vanishes at the
invariant state of its type. For $r=z_A$ and $s=z_D$, require
\begin{align}
 (b\otimes c)z-b(r)c(s)&\ne0
   &&\text{for all nonzero centered rows $b$ on $A$, $c$ on $D$},\label{covtest}\\
 a(r)b(r)&\ne0
   &&\text{for each pair of nonzero centered rows $a,b$ on $A$}.\label{pairtest}
\end{align}
In both displays the quantifier on $z$ is existential \emph{after} the rows
have been specified. The two witnesses may differ. In \eqref{pairtest} the rows
may be proportional. Covariance is unaffected by adding constants and is
\eqref{dettest} with $a=u_A$ on normalized inputs.

\Needspace{10\baselineskip}
\subsection{Main result}
A family of systems is \emph{cofinal} if every system is a tensor factor of some
member up to reversible identification. A fixed probe need not generate this family.
The probe type is fixed throughout a given test.

\begin{theorem}[Sharp rank threshold and fixed probe]\label{main}
Under the standing assumptions the following conditions are equivalent.
\begin{enumerate}
\item\label{item:matrix} There are simultaneous real order isomorphisms
$S_A:V_A\to\Herm(\HH_A)$ onto complex Hermitian matrices with positive semidefinite
cones, $u_A=\Tr\circ S_A$ and, for fixed unitaries $U_{AB}$,
\[
 S_{AB}(v\otimes w)=U_{AB}\big(S_A(v)\otimes S_B(w)\big)U_{AB}^* .
\]
In these coordinates $\cQ(A,B)=\CP(\HH_A,\HH_B)$ for all types, without a trace
constraint on this cone.
\item\label{item:rank} On every system $A$, no nonzero complex homogeneous quadratic
of rank at most four vanishes throughout $\cM_A$.
\item\label{item:signature} On every system $A$, no real homogeneous quadratic of signature
$(2,2)$ vanishes throughout $\cM_A$.
\item\label{item:probe} For one fixed nontrivial $D$ and every $A$ in a cofinal
family, every admissible triple has $L_{a,b,c}(z)\ne0$ for some $z\in\cM_{AD}$.
\item\label{item:split} For one fixed nontrivial $D$ and every $A$ in a cofinal
family, both \eqref{covtest} and \eqref{pairtest} hold with witnesses in $\cM_{AD}$.
\end{enumerate}
In conditions \ref{item:probe} and \ref{item:split} one may require pure states
of $AD$ as witnesses. Once any condition holds, every nontrivial probe works,
and every normalized state can be purified on a copy.
The bound in \ref{item:rank} cannot be lowered to three, even with transitivity by
actual reversibles and ordinary comparison.
\end{theorem}

Here \emph{ordinary comparison} means that for every ordered pair of pure states
$\psi,\phi$ on $XX$ with the same first marginal, some actual channel $T:X\to X$
satisfies $(\id_X\otimes T)\psi=\phi$. Under this extra condition the conclusion
includes \emph{all} finite instruments at their prescribed probabilities
(Corollary~\ref{ops}). The distinction between a cone of maps and an instrument
implemented in one procedure matters even with exact quantum state spaces.

\paragraph{How to read the proof.}
Spectral purification gives \ref{item:matrix}$\Rightarrow$\ref{item:rank} since
a homogeneous identity would then vanish on a cone with interior.
Complexification and the four independent coordinates in \eqref{dettest} give
\ref{item:rank}$\Rightarrow$\ref{item:signature}$\Rightarrow$\ref{item:probe}.
For the converse we treat \ref{item:probe} and \ref{item:split} in parallel.
Both give covariance. It supplies a finite set of marginals that cannot all
have extreme images under a nonconstant linear map. We use this to reduce any
failure to finite vertex orbits and to obtain a finite set of row directions
on powers of one restricted composite. Reversible transformations permute their products up to phases.
The main issue is to show that every row in these sets takes only values of
modulus zero or one on vertices. An estimate from two independent runs proves
this without choosing consistent phases. The second score condition, or the
remaining determinants, then forces a contradiction. Section~\ref{finite}
counts the pure preparations needed for a fixed pair. With a suitable
choice of cofinal family, even the marginal on the probe can be fixed
at its invariant state throughout (Corollary~\ref{fixedmean}).

\paragraph{Relation to existing reconstructions.}
Purification with reversible comparison is an operational route to quantum
theory \cite{cdp,nak}. The dense-marginal result \cite[Theorem~1]{dense} assumes
$\overline{\cM_A}=\Omega_A$ on every type. In that argument the squares of the
marginals span the full symmetric square, and density also enters the choice
of auxiliary inputs. Neither conclusion is used as a premise here.
Under the standing assumptions density in turn follows from
Theorem~\ref{main}. The gain is in what needs to be tested.

The single-orbit result \cite[Theorem~1]{orbit} starts with an infinite
orbit on two copies of a generator. This orbit contains every pure
product and witnesses covariance. Its fixed-probe extension
\cite[Theorem~1B]{orbit} already allows a probe to be paired with
different types. It retains the infinite orbit on the probe pair and
uses additional orbits containing all pure products. There the score
on the peripheral type is prescribed and the probe score may be chosen
in response. Here we require pure-state transitivity on all types,
specify scores on both systems, and allow witnesses obtained by
discarding arbitrary auxiliaries. No orbit is assumed infinite.
The two sets of initial assumptions differ in both the symmetry and
the experimental requirements.

We use the product metric, the single-letter obstruction and the
spectator restrictions of \cite{dense}, and adapt the finite-label
argument of \cite[Appendix~F]{orbit} to gates on unrestricted numbers
of positions. The crucial additional steps are the covariance reduction
of Lemma~\ref{nonextreme}, the modulus dichotomy in
Theorem~\ref{zeroone} and the assembly of a whole basis from two-label
witnesses in Section~\ref{complete}. Section~\ref{sharp} builds on
the two examples of \cite[Section~5]{orbit}. For the two-factor
example, the complex rank obstruction for simple tensors is known
\cite[Theorem~4.1]{moon}. We use it to establish sharpness in an
operational theory on every tensor power, even with reversible
comparison. Section~\ref{finite} treats optimal pure lists, including
the effect of prescribing a common probe marginal.

\section{From one probe to finite state polytopes}\label{reduce}

Assume either condition~\ref{item:probe} or condition~\ref{item:split} of
Theorem~\ref{main}. In both we may take $A$ arbitrary. Indeed, identify it
with a factor of a tested type $AB$, pad the rows by $u_B$ and discard
$B$ into the purifying system. Centering is preserved by the product rule for the means.
Even when the supplied witness is pure, discarding only guarantees
membership in $\cM_{AD}$. The pure-witness assertion will follow
in matrix coordinates. The same $D$ works for all $A$.

\begin{lemma}[Marginals with nonextreme images]\label{nonextreme}
For $n=\dim V_A>1$ and one fixed nonconstant real $c$ on $D$ there are
$n-1$ states $z_j\in\cM_{AD}$ such that
\[
 h_j=(I\otimes c)z_j-c((z_j)_D)(z_j)_A
\]
form a basis of $\ker u_A$. For every linear map $P$ nonconstant on
$\Omega_A$, at least one $P((z_j)_A)$ is nonextreme in $P\Omega_A$.
\end{lemma}
\begin{proof}
Failure to span would give a nonconstant real row $b$ annihilating all the
possible vectors $h$. Centering the two rows preserves covariance, so this
contradicts either test. If $P((z_j)_A)$ is extreme, conditioning on a
binary test of $D$ gives the same image on every normalized conditional
of positive weight. Expanding $c$ in physical effects gives $Ph_j=0$.
Vanishing for all $j$ would make $P$ constant on the base.
\end{proof}

\subsection{The filter algebra}
We give the reduction explicitly because \cite[Theorem~7]{dense} assumes
coverage by \emph{all} quadratics. For the trivial type $\mathbf 1$
write $\widehat E_X=\cQ(X,\mathbf 1)$ for the closed rescaled effect
cone. We have $\widehat E_X\subseteq C_X^*$. Put
\[
 G_X=\{g\in\mathrm{GL}(V_X):g,g^{-1}\in\cQ(X,X)\},\qquad
 K_X=\{g\in G_X:u_Xg=u_X\}.
\]
These are closed matrix groups relative to $\mathrm{GL}(V_X)$ with Lie
algebras $\fg_X,\fk_X$. Write $\fl_X$ for the complexification of $\fg_X$.
The compact group $K_X$ contains $R_X$ and fixes the centroid $m_X$.
A superscript $0$ on a group denotes its identity component. For $Z\in\fg_{XY}$,
a state $y$ and a physical effect $e$ on $Y$, let
$L=(I\otimes e)Z(\,\cdot\,\otimes y)$. When $e(y)>0$, contracting
$\exp(tZ/k)$ similarly, dividing by $e(y)$ and taking $k$th powers
gives $\exp(tL/e(y))\in\cQ(X,X)$ for both signs of $t$.
Mixing $e$ with $u_Y$ handles zero pairings by continuity. These slices
span the contractions on $\End(V_Y)$. Interchanging the roles yields
\begin{equation}\label{slice}
 \fg_X\otimes I+I\otimes\fg_Y\ \subseteq\ \fg_{XY}\
 \subseteq\ \fg_X\otimes\fg_Y.
\end{equation}
The right inclusion uses the intersection of
$\fg_X\otimes\End(V_Y)$ and $\End(V_X)\otimes\fg_Y$.

\begin{lemma}[The continuous alternative]\label{lie}
If the left inclusion in \eqref{slice} is strict for any pair, then
condition~\ref{item:matrix} of Theorem~\ref{main} holds throughout the family.
\end{lemma}
\begin{proof}
We detail the changes to \cite[Lemmas~8--11]{dense}. They concern
central projections and the multiplicity of a matrix factor.

\smallskip\noindent\emph{Central projections.}
The radical of $\fl_X$ is central. Indeed, triangularize the solvable
radical over $\C$. Its diagonal weights as a multiset are fixed under
the connected inner action by invariance of characteristic polynomials.
Thus each weight is fixed and the bracket of $\fl_X$ with the radical is
a strictly upper triangular ideal. It is the complexification of a real
ideal $\mathfrak n$ invariant under $R_X$. Take the least $j\ge1$ such
that some pure state $p$ is killed by all length-$j$ products in
$\mathfrak n$. If $j>1$, take $N\in\mathfrak n$ with $Np\ne0$ and let
$N^kp$ be the last nonzero power applied to $p$. Since
$t^{-k}\exp(tN)p\to N^kp/k!$ as $t\to+\infty$, the leading
coefficient is nonzero in the closed state cone and has strictly
positive mass. Invertible filters preserve extreme rays. Thus the
normalized limit is pure by compactness of the pure orbit. It is
killed at length $j-1$, a
contradiction. At $j=1$ transitivity and spanning give $\mathfrak n=0$.
Thus $\fl_X$ splits into its center and simple ideals. We use the
finite-dimensional Lie and representation theory in \cite{liebook,repbook}.

For a real central $Z$ the row $u_XZ$ has a constant value $a_i$ on each
component of the pure states. Indeed $R_X^0$ commutes with $Z$,
and its orbits are precisely the components, since they form a finite
partition into compact connected sets. The normalized trajectory of $\exp(tZ)p$
stays in its component. Its mass before normalization is $e^{ta_i}$.
On the span of that component the operators $e^{-ta_i}\exp(tZ)$ form a bounded
group. The spectrum of $Z$ on the complexified span therefore lies on
$\operatorname{Re}z=a_i$ with no nontrivial Jordan blocks. Component spans with distinct rates therefore
lie in disjoint spectral subspaces.
If there are several rates, scaling by the top growth and taking a
recurrent subsequence on the top space gives its projection $P\in\cQ(X,X)$.
There are finitely many $R_X$ conjugates, each acting by zero or identity
on each component. By transitivity the number fixing a component is constant.
Products over the fixing sets thus isolate the classes of components with
identical memberships. Summing the class projections outside $P$ gives
$I-P\in\cQ(X,X)$.

On a pure extension the maps $P\otimes I$ and $(I-P)\otimes I$ split the
state into proportional substates. Idempotence gives $u_XPr\in\{0,1\}$
for every $r\in\cM_X$. Both values occur and the row takes values in $[0,1]$
throughout the base. This contradicts Lemma~\ref{nonextreme}.
Hence each real central generator is scalar plus an element of $\fk_X$.
In a $K_X$-invariant metric the center is simultaneously diagonalizable
over $\C$. Any nonscalar unital associative subalgebra in it would contain
a nonscalar idempotent $P$. The commuting idempotents $P,\bar P$ have
real central sum with real spectrum, hence a scalar sum. Since
$u_X P=\alpha u_X$ with $\alpha=0$ or $1$, this sum is $2\alpha I$,
forcing $P=\alpha I$.

\smallskip\noindent\emph{The algebraic step.}
We use the algebraic proofs of \cite[Lemmas~9--10]{dense} with
\eqref{slice}, the center properties just proved, compact transitive
pure orbits and filters acting in both directions. We recall the
argument to make clear where the assumptions enter. In the local adjoint
decomposition each nonlocal term is a full tensor $\fs\otimes\ft$ of
simple ideals, each ideal with at most one partner. Indeed the tensor
is an irreducible module of multiplicity one. A component
$U\otimes\ft$ with $U$ central on the first side contains $I\otimes\ft$.
For $P,Q\in U$ and $Y_1,Y_2\in\ft$ its brackets contain
$PQ\otimes[Y_1,Y_2]$. A nonzero commutator shows $PQ\in U$,
since the coefficient commutes with the first local algebra.
Hence $U=\C I$. The same conclusion holds on the other side. After subtracting local terms, a real center--center term
is symmetric in a product metric and generates a bounded group, hence
vanishes. For an interacting ideal $\fs$, bracketing with a common first
entry gives $X^2\otimes[Y_1,Y_2]$ for $X\in\fs$.
The coefficient $X^2$ commutes with all the other first-side ideals,
and its central part is scalar by the calculation above.
Thus $X^2\in\C I+\fs$. Polarization and brackets
give associativity of $\C I+\fs$, a full matrix algebra on an irreducible
nontrivial summand. Two partners on one side would put products of
two commuting simple ideals inside the local Lie algebra with a nonzero
iterated bracket against both, impossible in a direct sum. The products
of nonzero commutators here are nonzero because the two commuting
matrix algebras represent their simple tensor product faithfully.

For any ideal giving this matrix algebra, the real representation in
\cite[Lemma~10]{dense} yields
\begin{equation}\label{matrixfactor}
 V_X=\Herm_d(\C)\otimes L,\qquad u_X=\Tr\otimes v,\qquad d\ge2 .
\end{equation}
Conjugation stability of an ideal of this matrix type is excluded by averaging a positive vector
over a compact subgroup with zero average on the defining module.
Two conjugate ideals act by left and right multiplication. The real form
gives congruences on the matrix factor, acting trivially on $L$.
In coordinates where the first factor of the $R_X^0$ action is unitary, averaging
over unitary congruences gives the trace projection on that factor.
The pullback of $u_X$ by this projection is a positive multiple of
$u_X$ on each pure component span by transitivity of $R_X^0$ there.
The projection preserves these spans by connectedness, so idempotence
makes every multiple one. This yields the unit in \eqref{matrixfactor}.
Rank-one compressions are limits of congruences. Taking a nonzero
compression and using transitivity within each pure component makes all
pure states simple tensors across \eqref{matrixfactor}, with a rank-one
matrix factor. These steps precede any use of an identity on marginals.

\smallskip\noindent\emph{Eliminating multiplicities with the same probe.}
For any other system $Y$, the matrix ideal either persists on $XY$ with
multiplicity $L\otimes V_Y$, or is paired with one on $Y$ with coordinates
$\Herm_e(\C)\otimes L'$. In the latter case its joint ideal consists of
the two acting ideals and their tensor product, the traceless part of the
joint matrix algebra. The multiplicity is $L\otimes L'$. This is the
fixed factorization in \cite[proof of Lemma~11]{dense}.
For the current pairing choose the defining modules so that the
participating ideals act on the left, transposing a local matrix
coordinate if necessary. This changes no multiplicity space. The
joint trace normalization acts within the joint matrix factor alone
and can be absorbed into its matrix coordinate $M$.
Every pure state on $XY$ factors across the respective cut. Discarding $Y$
in the paired case contracts
$M\otimes w$ to $(\Tr_e M)\otimes(I_L\otimes v')w$, since the unit on
$Y$ is $\Tr\otimes v'$. The unpaired case is immediate. Consequently
all members of $\cM_X$ factor across \eqref{matrixfactor}.
This reasoning holds for every matrix ideal on every retained type.
Applying it with $XY$ retained shows that \emph{all} of $\cM_{XY}$
factor across the indicated cut for $XY$, independently of which
further auxiliary is used. No factorization of $w$ inside
$L\otimes L'$ is required.

Now put $Y=D$. If the ideal is unpaired, a nonconstant matrix row
$\alpha\otimes v$ on $X$ is uncorrelated with every probe row on all
$\cM_{XD}$. If paired and $\dim L>1$, use
$\Tr\otimes\beta$ with $\beta$ independent of $v$ on $X$ and
$\gamma\otimes v'$ with $\gamma$ independent of trace on $D$.
Again the two rows act on opposite sides of the cut, so their covariance
vanishes identically. Both conclusions violate the probe condition.
Hence every such matrix ideal has multiplicity one.

All rank-one projectors now occur by congruences. Pullbacks of the unit
by invertible congruences exhaust the positive definite functionals.
Their closure gives $\widehat E_X=C_X^*$. The same holds
on $XY$ for arbitrary $Y$ since the joint ideal also has multiplicity one.
For pure $p$ on $X$ the states $p\otimes\Omega_Y$ form the face with
first marginal $p$. A matrix face is the full matrix base on its support,
and positive functionals on it extend by zero on the orthogonal complement.
The map $y\mapsto p\otimes y$ identifies the base of $Y$ with
this face. Inserting $p$ therefore gives $\widehat E_Y=C_Y^*$ as well.

We now have the inputs to \cite[Lemmas~5--6]{dense}. The simultaneous
choice of matrix orientations uses the full matrix bases and local
tomography. With these orientations, extension to a copy shows that
each event has positive Choi matrix, and the same holds for its closed
rescalings. Conversely let $\Phi_d$ denote the normalized maximally
entangled projector for a $d$-dimensional input. For a completely
positive map $M$, prepare $J_M=(M\otimes\id)\Phi_d$ in the rescaled
preparation cone and contract its reference and the input with the
effect represented by $\Phi_d$ in the closed effect cone.
Expanding $\Phi_d=d^{-1}\sum_{ij}|i\rangle\langle j|\otimes
|i\rangle\langle j|$ gives $M/d^2$. This proves
condition~\ref{item:matrix} without assuming a physical Bell measurement.
\end{proof}

\subsection{The alternative of finite vertex orbits}
Suppose for contradiction that condition~\ref{item:matrix} fails.
Then $\fk_{XY}=\fk_X\otimes I+I\otimes\fk_Y$ by Lemma~\ref{lie},
since the normalization derivatives of two local terms can only cancel
by opposite scalar shifts. In a $K_X$-invariant metric form
\[
 \mathcal D_X=-\sum_i Y_i^2,\qquad
 -\Tr(Y_iY_j)/\dim V_X=\delta_{ij}
\]
using a basis of $\fk_X$. The operator is positive semidefinite and
commutes with $K_X$. Its kernel $F_X$ is the fixed space of $K_X^0$.
Write $P_X$ for the corresponding Haar projection. The normalized trace
makes the two local bases jointly orthonormal since compact generators
are traceless. Hence
\[
 \mathcal D_{XY}=\mathcal D_X\otimes I+I\otimes\mathcal D_Y,\qquad
 P_{XY}=P_X\otimes P_Y .
\]

\begin{lemma}\label{projection}
For every nontrivial $X$, $\dim F_X>1$. The sets
$\Delta_X=P_X\Omega_X$ are polytopes with transitive finite groups
$\Gamma_X=R_X|_{F_X}$. Their products, marginals and restricted tests
support conditioning. The probe tests descend to these polytopes with
$\cM_X$ replaced by $\cN_X=P_X\cM_X$, the set of all marginals of
projected vertices.
\end{lemma}
\begin{proof}
Every spectral projection sends every pure state to an extreme point
of the image, because the projected orbit has constant norm. Suppose
$F_X=\R m_X$ for nontrivial $X$. For the smallest positive eigenvalue
$\lambda$ of $\mathcal D_X$ let $P_X^\lambda$ be its spectral projection.
Here $P_X=m_Xu_X$. Use the same notation for the $\lambda$-eigenspace
on $Y$, allowing the zero projection. Any positive eigenvalue of
$\mathcal D_X$ is at least $\lambda$, so the sum giving $\lambda$
has one zero summand, regardless of the spectral gap on $Y$. Thus
\[
 P_{XY}^{\lambda}=P_X^\lambda\otimes P_Y+P_X\otimes P_Y^\lambda .
\]
For pure $\psi$ on $XY$, $r=P_Y\psi_Y$ is extreme in $\Delta_Y$ by
applying the projection onto the joint zero eigenspace. On the face
$P_Yz_Y=r$, conditioning on $X$ and using extremality gives
$(I\otimes P_Y)z=z_X\otimes r$. Consequently
\[
 P_{XY}^{\lambda}z=(P_X^\lambda z_X)\otimes r+
                         m_X\otimes(P_Y^\lambda z_Y).
\]
The summands vary independently by product preparations and lie in
disjoint subspaces. Extremality of $P_{XY}^{\lambda}\psi$ forces
$P_X^\lambda\psi_X$ extreme in $P_X^\lambda\Omega_X$. This holds for
every $Y$ and contradicts Lemma~\ref{nonextreme} for the nonconstant map
$P_X^\lambda$.

The image of the pure orbit under $P_X$ is finite since $R_X^0$ acts
trivially there. All its points are vertices and span $F_X$.
The induced group therefore acts faithfully by permutations of a finite
set. Product projections preserve products of vertices and commute with
taking marginals. Each projected state is a physical state fixed by the
local projections, so contraction by a physical outcome leaves a projected
substate on the remaining positions. Restricted tests span. A projected
score $a$ lifts to $aP_X$, preserving independence and centering since
$P_X$ is onto $F_X$ and fixes $m_X$. Lifting the product scores gives
exactly the tests on $\cN_{AD}$. Equality with vertex marginals follows
by projecting a pure extension, or lifting a vertex to a pure state.
\end{proof}

Use on the $F_X$ simultaneous invariant inner products whose tensor
products are invariant on all words, scaled to make each $m_X$ a unit
vector dual to $u_X$. This is \cite[Theorem~14 and its concluding
normalization]{dense}. Its metric argument uses transitive compact
groups, pure products, placement, permutations and spanning positive
tests stable under conditioning. These hold by Lemma~\ref{projection},
taking the closed cones generated by the restricted tests. Each finite
group element has a physical reversible lift, since the image of the
dense subgroup in a finite group is surjective. Thus the cones of
restricted tests are invariant under pullback. Limits preserve
positivity in every fixed extension. The normalization is multiplicative
because the means are products. We denote the projected probe by $T$, with
$F_T=F_D$, $\Delta_T=\Delta_D$ and $u_T=u_D|_{F_D}$.
We use the same convention for its products.

\section{A finite action on one composite system}\label{action}

We now work entirely with the projected polytopes. We keep the projected
probe $T$ unchanged. Our goal is to work on powers of one type $Z=TW$,
where $W$ is obtained by restricting a finite bundle of auxiliaries.
Two features of this reduction are important. The auxiliary used for
one marginal need not work for any other. Also, a linear combination of
product tensors need not be a product. We therefore preserve specified
marginals and channels and apply a product-direction theorem only
\emph{after} restriction.

\subsection{Making two positions jointly visible}
Write $J_T f=f-f(m_T)u_T$ for the projection onto centered rows.
A row on $TTY$ has a joint term on the two $T$ positions when its
image under $J_T\otimes J_T\otimes I$ is nonzero. This definition
leaves the other factors unrestricted.

\begin{lemma}\label{activate}
For every nonconstant row $f$ of $T$, some pullback of
$f\otimes u_T\otimes u_Y$ by $\Gamma_{TTY}$ has a joint term on the two
$T$ positions. A finite list of actions, each followed in the pullback
by insertion of a specified vertex on $Y$, suffices for every such row.
\end{lemma}
\begin{proof}
We modify the last step of \cite[Theorem~15]{dense}. For real rows let
\[
 E=\bigcap_{Y,\,g\in\Gamma_{TTY}}\ker
 \big[f\mapsto(J_T\otimes J_T\otimes I)((f\otimes u_T\otimes u_Y)g)\big].
\]
For $f\in E$ and $g\in\Gamma_{TY}$, contracting the second position of
$(f\otimes u_Y)g$ with any vector of $F_Y$ gives a row in $E$.
Otherwise, apply the witnessing action on the first position and
fresh registers before doing the contraction. A nonzero joint term
after contraction was already nonzero before it. The old $Y$ and the
new auxiliary together are an allowed spectator, contradicting $f\in E$.

Fix $Y$ and put
\[
 K=\{k\in F_Y^*:(u_T\otimes k)g\in u_T\otimes F_Y^*
                         \text{ for all }g\in\Gamma_{TY}\}.
\]
Then $u_T\otimes K$ is invariant. Let $E_0$ be the centered part of $E$.
The invariant span $L$ of the pullbacks of $E\otimes u_Y$ lies in
\[
 E_0\otimes K+u_T\otimes F_Y^*.
\]
Indeed expand each pullback in a basis of $E_0$ and the unit using the
slice property. A coefficient outside $K$ at a centered basis row
would create a joint term by an action on $Y$ and a fresh $T$.
Independence of the basis rows prevents cancellation.

At a joint vertex the restriction of the $Y$ marginal to $K$ is extreme
in the restricted $Y$ polytope. The restriction map is equivariant,
and the image of the transitive vertex set is a transitive finite set
spanning its convex hull, hence consists of vertices. The image is the
whole restricted $Y$ polytope by products and discarding. Fix the
restriction $\lambda$ at such a vertex. On the resulting face, conditioning
on $T$ gives $(a\otimes k)z=a(z_T)\lambda(k)$ for every $k\in K$.
The image on $L$ is affinely a Cartesian product. Indeed keep the
$E$ evaluations on $T$ and subtract their linear combinations from the
remaining coordinates to leave functions of $z_Y$ only. All combinations
occur by product preparations. The joint vertex has extreme $L$ image,
again by invariance, so its $T$ marginal restricted to $E$ is extreme.
This holds for all $Y$, in particular for $Y=TY'$ when a
$TT$ preparation is the marginal of a vertex on $TTY'$.

The projected version of Lemma~\ref{nonextreme}, applied to restriction
to $E$ with probe $T$, forces $E=\R u_T$. A joint term survives insertion
of some spectator vertex by spanning. Finitely many such linear tests
have the same common kernel, by finite dimensionality. The assertion for
complex rows follows by taking real and imaginary parts.
\end{proof}

\subsection{The finite bundle and its restriction}
On $TT$ choose finitely many members of $\cN_{DD}$ witnessing the projected
determinant test or both projected tests \eqref{covtest}--\eqref{pairtest}.
For the determinant restrict $a,b$ to orthonormal pairs and $c$ to the
centered unit sphere, using any Euclidean metric for this selection.
Basis change in the two-plane multiplies the determinant by a nonzero
scalar. For the two separate tests use centered unit spheres. Nonvanishing
is open in the row parameters and these parameter spaces are compact.
Thus a finite subcover works. Include the witnesses of
Lemma~\ref{nonextreme} for $T$ as well.

Each witness is a marginal of a vertex on an extension. Bundle all these
extensions' auxiliary factors and all spectator systems from
Lemma~\ref{activate} into one type $C$, padding unused factors by vertices.
In this paragraph $T,C$ are two labeled positions, even if they share
physical constituents. Use the finite groups, tests and polytopes on
$T^iC^j$ for all $i,j\ge0$.

We invoke the spectator restriction of \cite[Lemmas~25 and~26]{dense}.
For clarity, the input consists of spanning polytopes on tensor spaces,
products of vertices that are vertices, consistent marginals, transitive
orthogonal groups admitting placements and permutations of like positions,
and spanning binary tests giving positive conditional states on every
complement. Lemma~\ref{projection} and the product metric give these
properties. The restriction replaces $C$ by $W$, possibly one dimensional,
with these same properties. Write $\Gamma_{i,j}$ for the resulting groups.
The conclusions we use are the following.
\begin{enumerate}
\item All $T$-only data are unchanged. Marginals on $T^i$ of vertices
on $T^iC^j$ are preserved as a set. Every channel on $T^i$ obtained by
adjoining a spectator vertex, acting by a group element and discarding
the spectator is still obtained in this way.
\item Put $Z=TW$. A real subspace $E$ of its state span containing $m_Z$
is called admissible if $E^{\otimes l}$ is invariant under $\Gamma_{l,l}$
for every $l\ge1$. If $\dim E>1$, it contains $x\otimes m_W$ for some
$x$ independent of $m_T$.
\item For each nonconstant complex row of $W$, some pullback after unit
padding on additional $T,W$ positions depends on a $T$ position.
\end{enumerate}
In particular the selected $TT$ inputs still occur as marginals of
vertices on $TTW$, and the channels in Lemma~\ref{activate} still
produce a joint term. The restriction need not preserve the full action
of a gate on arbitrary spectator inputs.

\paragraph{A single letter.}
Regard $Z$ as a letter and use the groups $\Gamma_{l,l}$ on its powers.
A row on $Z^l$ is \emph{additive} if it is a sum of single-position
rows padded by units. Every nonconstant row on $Z$ has some nonadditive
padded pullback. To see this, suppose all its pullbacks are additive.
Write each as a constant plus a sum of centered one-position rows,
combining terms at each position. This decomposition is unique by
inserting the mean in every other position.
Interchanging the $T$ factor of any summand with that of a fresh unit
position shows that this summand has no mixed $T,W$ term. Such a term
would become a joint term on two $Z$ positions. Consequently every
pullback is a sum of separate $T$ and $W$ rows. A nonconstant $T$ term
can be acted on with fresh $T,W$ positions by Lemma~\ref{activate}.
Leave every other old position, including its $W$ partner, untouched.
The joint term survives a specified spectator insertion, so it was
nonzero before insertion. This contradicts additivity on $Z$ positions.
If only the original $W$ term is nonconstant, conclusion 3 supplies
a pullback depending on $T$ and the same argument applies. Here and
below any unequal numbers of positions can be padded to equal numbers,
with different $T$ positions in different $Z$ letters.

\begin{lemma}[A row with product pullbacks]\label{row}
Some nonconstant complex row on $Z$ has only simple tensor pullbacks
under all unit paddings and all $\Gamma_{l,l}$, across the $l$ copies of $Z$.
\end{lemma}
\begin{proof}
We use the following form of \cite[Theorem~16]{dense}. For single-letter
data as above, if a minimal admissible real space $E$ of dimension $d>1$
has more than $d^k$ vertices in the image of the $k$-letter base under
$Q_E^{\otimes k}$ for some $k$, the claimed row exists. Here $Q_E$ is
orthogonal projection and minimality excludes proper admissible subspaces
of dimension greater than one. The positivity condition of that theorem
holds on the restricted faces. Their tests, preparations, group actions,
identities and discards preserve positivity with other slots present.
Composites, positive sums and limits retain the property. This is also
the construction of the restricted cones in \cite[Section~9.1]{dense}.

Choose such a minimal $E$, possible by finite dimension. We verify the
strict count with $k=2$. Write
\[
 H=\{x:x\otimes m_W\in E\}.
\]
By conclusion 2 it contains the mean and has dimension at least two.
It is invariant under the local group on $T$ by placement. Thus the
orthogonal projection $Q_H$ maps each $T$ vertex to a vertex of
$Q_H\Delta_T$. For one of the selected $TT$ marginals, the first
marginal $t$ satisfies $Q_Ht$ nonextreme, by Lemma~\ref{nonextreme}.
Pad a surviving $TTW$ vertex above this marginal by a vertex of $W$
to obtain a vertex on $Z^2$.

The image under $Q_E^{\otimes2}$ of each vertex on $Z^2$ is a vertex
by equivariance and transitivity. The image determines $Q_H t$ on the
first $T$ position, since
$(H\otimes\R m_W)\otimes\R m_Z\subseteq E^{\otimes2}$ and the unit rows
are dual to the means. The vertex just constructed therefore has image
different from every image of a product of four separate local vertices.
Those product images already span a space of dimension $d^2$, so at least
$d^2+1$ vertices occur. This verifies the required strict count.
\end{proof}

\subsection{An orthogonal set of row directions}
We explain how the single-letter argument of \cite[Appendix~F]{orbit}
applies with the nonadditive pullbacks just proved, whose length can
depend on the row. A line of rows on a word is called admissible here
if every padded pullback splits across the individual letters $Z$.
This usage for lines is distinct from the real subspaces above.
The property is closed by the two-by-two minors of flattenings.
Every subproduct of factors of a pullback inherits it, by further actions
with fresh slots and contraction of the untouched factors.

\begin{lemma}\label{alphabet}
There is a finite orthonormal list of complex rows on $Z$, containing the
unit and a nonconstant row, such that on every power the group permutes
the product lines of the list. We can take an inclusion-minimal
sublist with all these properties.
\end{lemma}
\begin{proof}
The unit line is isolated among admissible one-letter lines. Otherwise
normalize nearby representatives to value one at $m_Z$. A limiting unit
secant to the unit row would be nonzero and centered, with all pullbacks
additive. Indeed the tangent to a product at a product of units has
only single-position variations, obtained by inserting means in the
other positions. This contradicts nonadditivity. By compactness, unit
representatives of the remaining lines have absolute mean at most some
$\rho<1$.

Start with any admissible nonunit one-letter line. At least one exists
by Lemma~\ref{row}. A nonadditive pullback must contain at least two
nonunit factors. Iterating on one
such factor at a time with fresh letters gives arbitrarily many nonunit
factors. Evaluation at the invariant product mean now bounds the original
absolute mean by $\rho^l$ for arbitrarily large $l$. This proves centering
for every admissible nonunit line. There exists a nonunit line $[b]$ such that, for every neighborhood
$O$ of $[b]$ and every $j$, some pullback has at least $j$ factors
in $O$, counting multiplicities. Otherwise a finite subcover of the
compact nonunit set would give a uniform bound. For fixed $j$ select
$j$ such factors in successively smaller neighborhoods. Closedness
then gives admissibility of $b^{\otimes j}$.

Collect all individual factor lines arising from powers of $b$ and units.
Every product of collected lines is a subproduct of one such pullback by
parallel placement. Its translates therefore split into collected lines.
Let $L$ be the complex span of the collected one-letter rows. We work
in $\End(L^{\otimes l})$ at length $l$. Every conjugate of a
placed unit-line projection fixes or kills every generating product,
by centering. All these projections commute. Form the unital algebra of
one-letter operators generated by their one-position slices, obtained
by contracting all other operator factors with arbitrary linear
functionals. Adjoints are again slices because each parent projection
is self-adjoint and the contracting functional $\lambda$ may be replaced
by $A\mapsto\overline{\lambda(A^*)}$. To see commutativity, place two
parent projections with only the selected slot shared. Their zero
commutator, expanded in independent operator bases on the two disjoint
complements, gives zero commutators of the slices.

Each parent belongs to the tensor product of the slice algebras, by
expanding one position at a time. Every group normalizes the corresponding
tensor algebra. To see this on a placed generating slice, put all
contracted positions outside the word being acted on. Conjugate the
parent before slicing. It is still a conjugate of a placed projection,
and slicing commutes with the action on the word. Inverse actions give
equality. Thus the groups permute the products of the simultaneous
eigenspaces, preserving their dimensions. The unit line is itself one
of these blocks. Take a nonunit block of least dimension $s$ and a
nonzero row in it. A nonadditive pullback takes the padded block of
dimension $s$ to a product block with at least two nonunit factors,
of dimension at least $s^2$. Thus $s=1$. All rank-one blocks together
give the asserted list, since a product has rank one exactly when each
factor does. Among the finitely many sublists retaining the stated properties,
choose one of least size.
\end{proof}

\section{Transporting several rows at once}\label{transport}

Write $D_0$ for the finite set of labels of the minimal list in
Lemma~\ref{alphabet}, with $0$ the unit label. To avoid confusion with
the physical probe $D$, use $\Lambda_R=D_0^l$ on a register $R=Z^l$.
Choose unit representatives $b_x$, with $b_0=u_R$, using exact products
on words. If $g$ acts on states, write $gx$ for its permutation of row
labels under pullback, so
\[
 b_x g=\omega_g(x)b_{gx},\qquad |\omega_g(x)|=1 .
\]
Compose these permutations in pullback order. Write
$\pi(x)=\max_{r\in\Delta_R}|b_x(r)|>0$. For a joint state $z$ with
$|b_x(z_R)|=\pi(x)$ we have
\begin{equation}\label{factorpeak}
       (b_x\otimes h)z=b_x(z_R)h(z_{R'})
             \qquad\text{for every row $h$ on $R'$}.
\end{equation}
Indeed every normalized conditional of positive weight in a binary
test gives the same complex value by equality in the disk of radius
$\pi(x)$. Such tests span.

The following argument uses the finite-label method of
\cite[Lemmas~24--28]{orbit}. We include the details that ensure the method
works here. At a nonzero label we have an operation that increases its
support after zero padding. Its length can exceed two. The argument
requires no infinite orbit or continuous motion.

\begin{lemma}[Label arithmetic and transport]\label{frames}
There is a finite field $k$ of characteristic $p$ making each $\Lambda_R$
a vector space with coordinatewise operations. Every label permutation
from a gate is $k$-linear. Call a family of circle-valued functions on
$j$-tuples of labels a \emph{weight} if it is one at zero, invariant under
simultaneous gates and multiplicative under concatenation. Then
\begin{enumerate}
\item A unary weight $U$ has bicharacter polarization
$U(a+b)/(U(a)U(b))$ and satisfies $U(a)^{2p}=1$. A pair bicharacter
is a binary weight multiplicative separately under addition of each
argument. Its values are $p$th roots of unity.
\item Two ordered lists of $j$ independent labels over $k$ can be taken
one to the other by one gate after zero padding if and only if all
unary weights match on corresponding entries and all pair bicharacters
match on corresponding pairs.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Invariant functions.}
A compatible relation on tuples contains zero, is invariant under gates
and factors as a Cartesian product on words. The relation generated by
given tuples consists of all results of concatenating copies, adjoining
zero slots, acting by gates and retaining subwords. Unused slots can be
left idle until the end. A unary relation is trivial or full by minimality.
An invariant multiplicative function $w$ with values in $(0,1]$ and
$w(0)=1$ is identically one. For unary $w$ its one-set is a relation.
If only zero attains one, minimize $-\log w$ on the nonzero single-site
labels. Increasing the support of a minimizer would at least double the
positive minimum. For higher arity, restrict the first argument to zero
and use induction. Averaging over all other arguments now gives a unary
function with the same properties, so every original value is one.

\emph{Addition.}
Generate a ternary relation from all triples $(a,0,a),(0,b,b)$. A triple $(0,0,c)$
in it has $c=0$. Indeed the first two input words have disjoint supports
and the third is their union. If the first two images vanish on the
selected slots, exchange those slots with fresh zero slots and undo the
gate on the old slots. The first two \emph{rows} are fixed, including
their phases. If the third image had been active there, the resulting
third row would be nonconstant on the fresh block. Padding a row by units preserves its peak by discarding
and product preparation. Thus a product state can maximize the two
disjoint original rows simultaneously. Put the mean on the fresh block. Their union must still have nonzero expectation by
\eqref{factorpeak}, whereas the fresh centered factor makes it zero.

Let $C(a,b)$ count third entries. The reciprocals of $C(a,0)$ and
$C(0,a)$ satisfy the preceding invariant-function argument and equal one.
The fraction of $b$ with $C(a,b)>0$ does too. Thus all pairs occur, and
$1/C(a,b)$ is likewise one. Denote the unique third entry by $a+b$.
The axes give a two-sided identity. Gates preserve this operation.
The fractions of $b$ commuting with $a$ and of pairs $(b,c)$ giving
associativity with $a$ are positive, multiplicative, invariant and one
at zero. Hence both laws hold. The reciprocal number of $b$ with
$a+b=a$ likewise equals one. Thus there is no nonzero idempotent.
Some positive multiple of each element of a finite commutative monoid
is idempotent by eventual periodicity, giving inverses here. The subgroup
of elements killed by a prime $p$ dividing some element order is a
nontrivial unary relation, so the exponent is $p$.

\emph{Scalars and relations.}
The additive endomorphisms acting coordinatewise and commuting with
every gate form a finite division ring, since kernels and images are
unary relations. This ring is a field $k$ by Wedderburn's theorem
\cite{wed34}. Every compatible relation is given by homogeneous linear
equations over $k$. To prove this by induction, project away its last
argument, parametrize the projection by free coordinates using linear
elimination and pull back the relation to these coordinates.
The fiber at zero is full or trivial. In the first case the fraction
of allowed last entries, in the second the reciprocal of their number,
is a positive invariant multiplicative function equal to one at zero.
Thus there is either no constraint or a graph of a compatible function
$F$ with $F(0)=0$. For a free index $i$ the fraction of tuples $v$
satisfying
\[
 F(v+e_i a)=F(v)+F(e_i a)
\]
is positive since $v=0$ qualifies, and it is one at $a=0$.
The same argument makes the identity universal. Hence $F$ is a sum of
additive one-variable maps commuting with the gates, thus a linear
form over $k$. This also handles a projection with no free coordinates.

\emph{Weights.}
Process the nonempty subsets of arguments in order of increasing
cardinality. At each step divide the current residual weight by its
restriction with all arguments outside the selected subset set to zero.
Each extracted factor is one if any of its own arguments is zero.
For such a factor $W$ of arity at least two, the fraction of $z$ with
\[
             W(a+z,v)=W(a,v)W(z,v)
                   \qquad\text{for every remaining tuple }v
\]
is positive, invariant, multiplicative and one at zero. The universal
quantifier makes it multiplicative, since setting the entire context on
one factor to zero isolates the other factor. Thus $W$ is separately
a character in each variable. At arity at least three, averaging over $v$
gives a positive function of $a$. Averaging one character gives zero or
one and setting another argument to zero guarantees a positive fraction
of ones. This average is invariant, multiplicative and one at zero.
Consequently all higher factors are trivial. The polarization of a unary
weight is a normalized binary factor. Iterating addition gives
$1=U(a)^p B(a,a)^{\binom p2}$ for its polarization $B$, proving the
exponent bound, including $p=2$.

\emph{Simultaneous transport.}
View an ordered frame as a word with $j$ entries in each column.
Identify words related by gates after zero padding. Concatenation gives
a commutative monoid, with independent classes forming a nonempty ideal
$I$. The use of multiplicative invariants is related to \cite{jer34}.
For an independent word $w$ and any prescribed word $c$ we claim
$w=c+r$ in the monoid for some remainder $r$.

For each nonzero coefficient vector in $k^j$, count the nonzero positions
of the corresponding linear combination. Act on one active position
and fresh zeros to increase the chosen count. No other count decreases
because the operation is linear and invertible and uses only one old
position. Thus all counts can be made at least $Nj$ for any prescribed
$N$. Extract $N$ disjoint independent subwords of at most $j$ positions
each, successively decreasing the common coefficient kernel to zero.
There are finitely many such patterns. Each generates the full relation
of arity $j$, since no nonzero linear equation holds on all its columns.
Finitely many copies of any one pattern therefore produce $c$ on selected
slots. Take $N$ sufficiently large for some pattern to occur at least
the largest required number of times. Keep all unused outputs in $r$.
This construction uses only zero padding in addition to $w$.

For $a,b\in I$, producing $b+b$ from $a$ gives $a=b+t$ with $t\in I$.
Thus $b+I=I$. Choose $e\in I$ with $b+e=b$. Expressing every other
element as $b+t$ shows that $e$ is an identity on $I$. Surjectivity
gives inverses. The map $m\mapsto m+e$ retracts the monoid onto this
abelian group. It is finitely generated since there are only finitely
many single columns. Its circle characters separate points and pull back
to weights. Agreement of the specified unary and pair data therefore
identifies the two independent classes. Necessity follows from invariance.
\end{proof}

\Needspace{7\baselineskip}
\begin{corollary}\label{norm}
Every listed coefficient has $\pi(x)\le1$.
\end{corollary}
\begin{proof}
For $x\ne0$, Lemma~\ref{frames} transports $x$ to $1+2p$ copies of
itself, since all the weights match. The peak is unchanged under gates,
phases and unit padding. Independent maximizing states thus give
$\pi(x)\ge\pi(x)^{1+2p}$. The unit has peak one.
\end{proof}

\paragraph{The labels read on $T$ alone.}
Swap the $T$ factor of a listed one-letter row with that of a fresh
unit letter. The output splits between the two copies of $Z$,
forcing the original row to be simple across $T,W$ by the flattening
rank. Both constituent rows padded by the opposite unit are listed.
Conversely the swap assembles any two such constituents. On labels its
partial outputs on $(x,0)$ therefore give complementary $k$-linear
projections. Indeed, if the outputs on $(x,0)$ are $(P_Wx,P_Tx)$,
they fix their respective single-factor labels and kill the others.
The swap fixes $(x,x)$, so $P_W+P_T=I$. Denote the corresponding subspaces of $\Lambda_Z$ by
$U$ (rows on $T$) and $V$ (rows on $W$). We have $U\ne0$.
Otherwise every padded translate of a nonconstant listed row would ignore
all $T$ positions, contradicting conclusion 3 of the restriction after
padding to equal numbers of positions. Every invariant pair bicharacter
pairs $U$ and $V$ trivially in both orders. Indeed a partial swap with
a fresh letter separates the two arguments onto different positions.

\paragraph{Orthogonality for all bicharacters.}
Fix a primitive $p$th root and write each pair bicharacter additively
as an $\F_p$-bilinear form $B$. A nonzero such family is nondegenerate
on every register, since its left and right radicals are compatible
unary relations. Fix one nonzero $B$ if it exists. Any other form is
$B'(a,b)=B(\lambda a,b)$ for some $\lambda\in k$. Indeed the unique
additive operator $T_R$ defined by $B'(a,b)=B(T_Ra,b)$ satisfies
$T_R g=gT_R$ by invariance and nondegeneracy. Multiplicativity of
the bicharacters makes $T_{Z^l}=T_Z^{\oplus l}$, so $T_Z$ belongs to
the scalar field constructed in Lemma~\ref{frames}. This applies
also to transposes and to $B(a,\eta b)$ for any $\eta\in k$. For $x\ne0$ let $H_x$ consist of the labels orthogonal
to $kx$ in both orders for all these forms. It is a $k$-subspace and
\begin{equation}\label{codim}
       \operatorname{codim}_{\F_p}H_x\le [k:\F_p].
\end{equation}
It suffices to impose $B(\lambda x,h)=0$ for a prime-field basis of
$\lambda$ in $k$. These equations imply all the others by the
description of $B'$ and its transpose. Applying the same description
to $B(a,\eta b)$ proves stability of their common kernel under $k$.
If all forms vanish, $H_x$ is the entire space.
Call an additive subgroup \emph{neutral} if every unary weight on it
and every pair bicharacter within it are trivial. The diagonal of $2p$
copies of a label space is neutral.

\section{Why a nonzero coefficient must have modulus one}\label{sat}

For any vertex $r$ of a register $R$, define
\[
 S(r)=\{x\in\Lambda_R:|b_x(r)|=1\}.
\]
The size of this set is the same at all vertices on that register,
because gates permute the lines and the vertex action is transitive.
It is multiplicative on product vertices by Corollary~\ref{norm}.
The main step is to recover the modulus at one vertex by correlating
a retained row with several sets of readouts. Two independent executions
of the same gate remove every row phase.

\begin{theorem}[Saturation at vertices]\label{zeroone}
For each listed label $x$ and each vertex $r$,
$|b_x(r)|\in\{0,1\}$.
\end{theorem}
\begin{proof}
First assume $x\ne0$ and $\F_p x$ neutral. Set
\[
 \mu=|b_x(r)|^2,\qquad \nu=|b_{-x}(r)|^2,
 \qquad
 \alpha=\max\{|b_x(s)|:s\in\Delta_R,\ |b_a(s)|=1\ (a\in S(r))\}.
\]
The maximum exists and $\alpha\le1$. We prove that $\mu>0$ forces
$\mu\le\nu$ and $\mu\le\alpha^4\nu$.

\smallskip\noindent\emph{One gate with many readout targets.}
Fix $N>1$ with $N\equiv1\pmod{2p}$. On $N$ copies of $R$, let $x_i$
denote $x$ in position $i$ only and put
\[
      E(a)=(a,\ldots,a),\qquad d_i=x_i-E(x).
\]
The diagonal $E$ preserves all weights. Each $d_i$ has trivial unary
weights, and all $d_i$ pair trivially with one another by neutrality of
$\F_p x$. They also pair trivially in both orders with every $E(a)$,
since $B(E(a),d_i)=(1-N)B(a,x)=0$ and likewise in the reverse order.

Take $N$ groups of $h$ additional registers, each carrying the same
nonzero label $y$, written $y_{it}$ on its own position. By
Lemma~\ref{frames} one gate realizes the following pullback prescriptions
after zero padding. The desired assignments are
\[
       a\longmapsto E(a)\quad(a\in\Lambda_R),\qquad
       y_{it}\longmapsto y_{it}+d_i
       \quad (1\le i\le N,\ 1\le t\le h).
\]
Prescribe a basis on the retained register and all target labels.
In each frame the private positions first force every target
coefficient in a relation to vanish. Injectivity of $E$ then gives
independence on the retained register. The preceding
pairings and the polarization formula verify all weight equalities.

Prepare $r^{\otimes N}$, a maximizing state for $b_y$ on each target,
and arbitrary normalized blanks for the padding. Write $\beta$ for the
value of $b_y$ on this maximizing state, so $|\beta|=\pi(y)>0$.
On the output register retained for $a$, every old label in $S(r)$
still has modulus one since its pullback is diagonal. Equality in the
disk bound keeps all these moduli one on each positive-weight conditional
state obtained by reading the targets.

\smallskip\noindent\emph{Independent repetitions.}
The calculation requires only positive conditional states and
spanning tests on the restricted polytopes. Write $b_y=\sum_j c_j e_j$
in restricted binary outcomes. Select $j$ with probability $q_j>0$,
report $c_j/q_j$ on success and zero otherwise. This is a bounded
complex score. Choose tests independently on distinct targets.
Successive conditioning defines the entire joint record. Use two
independent runs with the same gate and input states.
Write $s_{it},s'_{it}$ for the two scores and
$\sigma,\sigma'$ for the normalized conditional retained states given
their respective complete records. Put
\[
 Y_{ih}=\frac1h\sum_{t=1}^h
           \frac{s_{it}\overline{s'_{it}}}{|\beta|^2},
 \qquad L_h=b_x(\sigma)\overline{b_x(\sigma')}.
\]
Let $D_{it}=s_{it}\overline{s'_{it}}/|\beta|^2$. For any set
$J$ of distinct target positions and $\epsilon\in\{0,1\}$ put
$\xi=\epsilon E(x)+\sum_{(i,t)\in J}d_i$. Then
\begin{equation}\label{rawmoment}
 \E\!\left[L_h^\epsilon\prod_{(i,t)\in J}D_{it}\right]
       =\prod_{j=1}^N |b_{\xi_j}(r)|^2 .
\end{equation}
Indeed the two runs give the absolute square of one product-row
expectation, divided by $|\beta|^2$ per target. Including $L_h$ inserts
the retained row by summing the unnormalized conditional states.
The output rows act on distinct positions. Their tensor product has
the sum of the padded labels, and that label is transported linearly.
No multiplication rule for two scores on the same position is being
assumed. The phase cancels in the absolute square and the target
inputs cancel the denominators, proving \eqref{rawmoment}.

In each group expose pairs of outcomes successively. The expectation
of $D_{it}$ given all earlier pairs has modulus at most one. Each run
conditions on its own record and the two conditional expectations
before rescaling are bounded by $\pi(y)$. Subtracting the conditional
expectations gives bounded martingale differences, orthogonal in mean
square. Their average has squared $L^2$ norm $O(1/h)$. The average
of the conditional expectations belongs to the unit disk. Thus for
$Z_{ih}=Y_{ih}/\max(1,|Y_{ih}|)$ we have
\[
       \E|Y_{ih}-Z_{ih}|^2=O(1/h),\qquad |L_h|\le\alpha^2 .
\]

Keep $N$ fixed. In any of the following moments we can replace
$Z_{ih}$ by $Y_{ih}$ at a cost $o(1)$ by boundedness and the preceding
estimate. In products of averages, terms with a repeated target have
total contribution $O(1/h)$. For the remaining terms the three labels
$\xi$ in \eqref{rawmoment} are $pd_i=0$, $E(x)+d_i=x_i$, and
$d_i-d_j=x_i-x_j$, respectively. Consequently
\begin{equation}\label{moments}
 \E Z_{ih}^p\to1,\qquad \E[L_h Z_{ih}]\to\mu,\qquad
 \E[Z_{ih}Z_{jh}^{p-1}]\to\mu\nu\quad(i\ne j).
\end{equation}
Since $p\ge2$ and $|Z_{jh}|\le1$,
$\E|Z_{jh}^{p-1}-\overline{Z_{jh}}|^2\le
2-2\operatorname{Re}\E Z_{jh}^p\to0$. Hence the final limit in
\eqref{moments} also holds with $\overline{Z_{jh}}$ in the second factor.

\smallskip\noindent\emph{The second-moment bound.}
Cauchy--Schwarz, followed by $h\to\infty$ at fixed $N$, gives
\[
 \mu^2=\lim_{h\to\infty}\left|\E\!\left[L_h\,\frac1N\sum_i Z_{ih}\right]\right|^2
  \le\alpha^4\left(\frac1N+\left(1-\frac1N\right)\mu\nu\right).
\]
This holds for arbitrarily large $N\equiv1\pmod{2p}$. If $\mu>0$ then
$\mu\le\alpha^4\nu\le\nu$, in particular $\nu>0$. Applying the same
argument to $-x$ gives $\nu\le\mu$. Thus $\alpha=1$. Any vertex of
positive weight in a decomposition of a maximizing state for $\alpha$
saturates every member of $S(r)$ and also $x$. The common cardinality
of the saturated sets forces $x\in S(r)$.

For arbitrary $x\ne0$, use the label consisting of $2p$ copies of $x$.
Its prime-field line is neutral, and $r^{\otimes 2p}$ is a vertex.
The modulus there is $|b_x(r)|^{2p}$, proving the assertion.
The unit label has value one.
\end{proof}

\begin{lemma}[Linearity of saturated labels]\label{fieldspan}
For every vertex $r$ on $R$, $S(r)$ is a $k$-linear subspace of $\Lambda_R$.
\end{lemma}
\begin{proof}
For nonzero $x,y\in S(r)$ start with the two labels on separate private
copies. To each add its diagonal on a common block of $2p$ further
copies. Neutrality of this diagonal and independence from the private
copies give a transport by Lemma~\ref{frames}. Put $r$ on every copy.
The two original disjoint rows are saturated at the output, so their
product has modulus one by \eqref{factorpeak}. Its pullback has the
label $x+y$ on every common position. Thus $x+y\in S(r)$.
This proves $\F_p$-linearity.

Here is a conditioning observation. Let $kx$ be a nonzero neutral line.
Starting from any vertex, one can saturate all of $kx$ while keeping
every old saturation in $H_x$. For each $0\ne v\in kx$, fix a $k$-basis
of $H_x$ pointwise and send a fresh private label $y\ne0$ to $y-v$,
using zero padding as needed.
This is a transport of independent frames with matching weights,
since $kx\subset H_x$ and $v$ pairs trivially with $H_x$.
Put the current vertex on $R$ and a vertex with nonzero $b_y$ on the
new register. The joint output row with labels $v,y$ pulls back to
the single $y$ line up to phase. Its expectation is nonzero. Expand
the second row in spanning effects. Some positive-weight conditional
state on $R$ therefore has a nonzero $v$ coefficient. All previous
saturations in $H_x$ survive conditioning since their labels were fixed.
Choose a vertex of the conditional state with nonzero $v$ coefficient.
By Theorem~\ref{zeroone} it saturates $v$. Iterate over the finite line.

Write $S=S(r)$ and $V_0=\lin_k S$. Suppose $a\in S$ but $ka\not\subset S$.
On $n=2p|k|$ copies form $x$ by listing each $\lambda a$, $\lambda\in k$,
exactly $2p$ times. Then $kx$ is neutral, is contained in $V_0^n$ and
has trivial intersection with $S^n$, since each nonzero rescaling still
runs through the entire line $ka$. The preceding observation gives
a vertex $z$ on $R^n$ with
\[
 S(z)\supseteq (S^n\cap H_x)\oplus kx\quad\text{over }\F_p.
\]
The intersection loses at most $[k:\F_p]$ dimensions by \eqref{codim},
and the line gains exactly that many. By transitivity $S(z)$ and
$S^n=S(r^{\otimes n})$ have the same cardinality. Equality is necessary
throughout, so
\[
 S(z)=(S^n\cap H_x)\oplus kx,\qquad
 \operatorname{codim}_{S^n,\F_p}(S^n\cap H_x)=[k:\F_p]>0 .
\]
In particular $V_0^n$ is not contained in $H_x$.
But then $\lin_k S(z)\subseteq V_0^n\cap H_x$ has dimension strictly
smaller than $\dim_k V_0^n$, contradicting transitivity and linearity of
gate permutations.
\end{proof}

\section{Completing the reconstruction}\label{complete}

Use $R=Z^2$ and identify $U$ with the labels supported on the first
$T$ alone. For $x\in U$ write $f_x$ for the corresponding row of $T$,
so that $b_x$ is $f_x$ padded by the remaining units. Let $\mathcal B$
be the first $T$ marginals of vertices of $R$. It includes all vertices
of $T$. The selected $TT$ preparations of Section~\ref{action} are
marginals of vertices of $R$, by adjoining one more $W$ vertex. In
particular their first marginals lie in $\mathcal B$.

\begin{lemma}[Two labels on the probe]\label{two}
For any nonzero $x,y\in U$ there is a vertex of $R$ saturating both.
\end{lemma}
\begin{proof}
Suppose there is none. By Theorem~\ref{zeroone},
$f_x(t)f_y(t)=0$ for every $t\in\mathcal B$. Choose nonzero real or
imaginary parts $a,b$ of $f_x,f_y$, respectively. They are centered
and independent. Otherwise one would vanish on all vertices of $T$.
This already contradicts the selected witnesses for \eqref{pairtest}
in the case of the split tests.

For the determinant test take any selected $TT$ preparation $z$ and
let $t$ be its first marginal. If $a(t)\ne0$ then $|f_x(t)|=1$.
After conditioning on an outcome at the second $T$, every positive-weight
conditional has the same $f_x$ value, since the disk bound holds on the
entire base by product padding. Each vertex in a decomposition of that
conditional also has this value. At all those vertices $f_y$ vanishes.
Spanning of the binary tests therefore gives $(b\otimes c)z=0$ for
every $c$. Interchanging the roles gives $(a\otimes c)z=0$ whenever
$b(t)\ne0$. Thus both determinant terms vanish on every selected
preparation, contrary to the choice of the finite list.
\end{proof}

\begin{lemma}[Simultaneous saturation of a basis]\label{full}
Every vertex of $R$ saturates every label of $R$.
\end{lemma}
\begin{proof}
Fix a $k$-basis $a_1,\ldots,a_j$ of $\Lambda_R$. We construct independent
words $w_1,\ldots,w_j$ with the same weights as this basis and a common
saturating vertex. Start each $w_i$ with $a_i$ on its own copy of $R$,
all other words zero there. Choose a vertex with nonzero $b_{a_i}$ on
that copy, which exists by spanning and saturates by Theorem~\ref{zeroone}.
These positions supply independence, all unary data and all diagonal
pairings.

If a nonzero invariant bilinear form $B$ exists, use it as in
Section~\ref{transport}. Its restriction to $U$ is nondegenerate since
$U$ and $V$ are orthogonal in both orders. For each $i<l$, fix some
$r\ne0$ in $U$ and choose $s\in U$ with
\[
           B_Z(\lambda r,s)=B_R(\lambda a_i,a_l)
                  \qquad(\lambda\in k).
\]
Indeed the right side prescribes an $\F_p$-linear functional on $kr$,
which extends to $U$. By the description of all forms, this matches
every pairing, including transposes, on the two different entries.

If $s\ne0$, use one new $R$ block with $r,s$ in the first $T$ position
of $w_i,w_l$, respectively, at a vertex from Lemma~\ref{two}. Put zeros
in every other word there. For each of $r,s$, add $2p-1$ copies of that
label on separate new private blocks of its word, using a saturating
vertex on each. This cancels the unary and diagonal contributions of
the new positions without changing their mutual pairing. If $s=0$
all required cross pairings are trivial and no block is needed.
In the absence of nonzero forms the initial words already suffice.

The product of all chosen vertices saturates every $w_i$. Use
Lemma~\ref{frames} to pull back the padded $a_i$ to the $w_i$,
filling zero slots with arbitrary vertices. At the output all padded
basis labels are saturated. Lemma~\ref{fieldspan} gives saturation of
the entire padded label space of $R$. On taking its marginal, any vertex
of positive weight in a decomposition saturates all those rows by the
disk bound. Transitivity proves the claim.
\end{proof}

\begin{lemma}[Pure witnesses in matrix coordinates]\label{purewit}
On a complex quantum pair every admissible determinant and each
separate test has a pure joint witness. This holds also for complex
scores with independence taken over $\C$.
\end{lemma}
\begin{proof}
For every fixed determinant parameter, choose pure projectors of $A$
with unit vectors $v,w$ such that $a_v b_w-a_w b_v\ne0$, where $a_v$
denotes the expectation on the projector of $v$. They exist because
pure projectors span. Choose orthogonal unit vectors $e,f$ on $D$ with
$c_e\ne c_f$ by diagonalizing a nonscalar Hermitian part of the probe
row (real or imaginary). The two projectors of
$(v\otimes e\pm w\otimes f)/\sqrt{2}$ have the same first marginal.
Averaging the determinants cancels the cross terms in the second row
and gives $(c_f-c_e)(a_v b_w-a_w b_v)/4$. Thus at least one value is
nonzero. Covariance is the case with first row $u_A$. For
\eqref{pairtest}, a nonzero score on a one-dimensional projector,
after clearing the normalization, is a nonzero polynomial in the
real and imaginary coordinates of the vector. The product of two such
polynomials is nonzero at some vector. Normalize it and append a pure probe.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{main}]
Choose $0\ne x\in U$. Each selected $TT$ marginal now has first
marginal saturating $f_x$. By conditioning, as in \eqref{factorpeak},
the covariance of any nonzero real or imaginary part of $f_x$ with
every second-position score vanishes on the entire list. This contradicts
\eqref{covtest}, or \eqref{dettest} with $a=u_T$. It excludes the finite
alternative for either hypothesis. Lemma~\ref{lie} therefore gives
condition~\ref{item:matrix}.

In the matrix coordinates a state with spectral data
$(p_i,|i\rangle)$ is the first marginal of the projector onto
$\sum_i\sqrt{p_i}\,|i\rangle\otimes|i\rangle$ in the product coordinates
on two copies. Thus a homogeneous identity on $\cM_A$ vanishes on the
entire positive cone and is zero. The rank and signature implications
follow as in Section~\ref{intro}. For the converse to both probe tests,
Lemma~\ref{purewit} applies to each pair of nontrivial systems. The tests on a trivial retained system are vacuous.
Proposition~\ref{sharpmodel} establishes sharpness.
\end{proof}

\begin{corollary}[Actual instruments]\label{ops}
Under any of the equivalent conditions of Theorem~\ref{main},
ordinary comparison is equivalent to physical availability of all
finite quantum instruments between the given types at their prescribed
probabilities.
\end{corollary}
\begin{proof}
We spell out the implementation step of \cite[Theorem~2]{dense},
also a consequence of \cite{ordinary}. For each type $X$ compare a
maximally entangled pure state on $XX$ with its conjugate by an
arbitrary unitary on the second copy. They are both available states
with the same first marginal. The actual comparing channel has exactly
the Choi matrix of that unitary channel, so every unitary channel is
available. This applies to composites as well.

The distinguishing binary test supplies two orthogonal pure flags,
by choosing pure components of the two distinguishable states.
Products supply any finite number of readable flags. For an instrument
$X\to Y$ with Kraus operators $K_{ia}$ grouped by outcome $i$, use
flags $f_{ia}$ on a register $F$. On the subspace of $XYF$ with $YF$
initialized in a pure blank, prescribe the isometry
\[
 \psi\otimes\mathrm{blank}\longmapsto
 x_0\otimes\sum_{i,a}K_{ia}\psi\otimes f_{ia}
\]
with $x_0$ a fixed unit vector on $X$. The sum of the branches preserves
trace, so this extends to an available unitary on $XYF$. Read the flags,
keep $i$, and discard $X$ and the flag system. Conversely, two pure
extensions on $XX$ with equal first marginal are connected by a
unitary on the second copy by Schmidt decomposition. Its one-outcome
instrument suffices for comparison.
\end{proof}

\section{Why rank three does not suffice}\label{sharp}

We adapt the two-factor example of \cite[Section~5]{orbit}.
The obstruction persists on every power of a single wire. Each wire
has two quantum parts. Within each part we allow entanglement across
arbitrarily many wires. Between the parts we allow classical correlations.

\begin{proposition}[A sharp two-factor example]\label{sharpmodel}
There is a locally tomographic theory with connected pure-state sets,
transitivity by actual reversibles and ordinary comparison, in which
complex quantum reconstruction fails. On every nontrivial system the
least rank of a nonzero complex homogeneous quadratic vanishing on all
purifiable marginals is four. Every nonzero real quadratic identity of
this kind has at least two positive and two negative directions, and
the signature $(2,2)$ is attained.
\end{proposition}

\begin{proof}
The types are $C^n$, $n\geq 0$, with $C^0$ trivial. Regroup the factors
of $C^n$ as
\[
 H_n=(\C^2)^{\otimes n},\qquad K_n=(\C^3)^{\otimes n}.
\]
Write $\mathcal D(H)$ for the density matrices on $H$. For $X=C^n$ set
\[
 V_X=\Herm(H_n)\otimes_{\R}\Herm(K_n),\qquad
 \Omega_X=\operatorname{conv}
 \{\rho\otimes\sigma:\rho\in\mathcal D(H_n),\
                         \sigma\in\mathcal D(K_n)\}.
\]
These are compact bases with normalization given by the trace. Allow
all finite instruments whose branches are finite sums of products
$M\otimes N$ of completely positive maps on the respective parts and
whose total map preserves trace. Each branch preserves the state cone
on every extension, by applying the two maps separately to each product
in a decomposition. Composing or tensoring branches again gives sums
of products, and the trace condition is preserved under conditioning
on recorded outcomes. This also allows randomization, grouping outcomes,
wire permutations, discarding and preparation of every stated density
matrix in $\Omega_X$.

Products of quantum tests on the two parts include a test distinguishing
two orthogonal qubit inputs. Such tests span the dual because rank-one
projections span each Hermitian space. The same basis argument for
states, with factors reordered, gives $V_{XY}=V_X\otimes_{\R}V_Y$ and
local tomography. Pure states are precisely products of rank-one
projections. They are extreme even among all density matrices, and
their convex hull is $\Omega_X$. They form a connected set on which
the actual product unitaries act transitively.

For any auxiliary $Y=C^k$, a pure state of $XY$ is the product of a
pure state on $H_n\otimes H_k$ and one on $K_n\otimes K_k$. Its
$X$ marginal is $\rho\otimes\sigma$ with
$\operatorname{rank}\rho\leq 2^k$ and
$\operatorname{rank}\sigma\leq 3^k$. Conversely these bounds suffice
by separate spectral purifications. Thus even with arbitrary auxiliaries
\begin{equation}\label{sharpM}
 \mathcal M_X=\{\rho\otimes\sigma:\rho\in\mathcal D(H_n),\
                                    \sigma\in\mathcal D(K_n)\},
\end{equation}
and a copy suffices for every member. Two pure extensions on the same
$XY$ with equal first marginal have equal reductions on each of
$H_n,K_n$. In a fixed eigenbasis of either reduction, both purifying
vectors have expansions $\sum_j\sqrt{\lambda_j}\,e_j\otimes f_j$
over the positive eigenvalues, with possibly different orthonormal
families $(f_j)$ on the corresponding auxiliary part. A unitary there
maps the first family to the second. Taking the product of the two
unitaries gives an actual reversible on $Y$, proving ordinary comparison
in particular for $Y=X$.

For $n\geq 1$, choose distinct $\rho_0,\rho_1$ and distinct
$\sigma_0,\sigma_1$. The equal mixture of $\rho_i\otimes\sigma_i$
for $i=0,1$ differs from the product of its two reductions by
$(\rho_0-\rho_1)\otimes(\sigma_0-\sigma_1)/4$. It has no purification.
Compatible complex matrix state spaces would purify it on a copy.

Now let $q$ be a nonzero homogeneous quadratic identity on
\eqref{sharpM}, with real or complex coefficients in real Hermitian
bases. The polynomial $(x,y)\mapsto q(x\otimes y)$ vanishes for all
positive definite $x,y$ by rescaling their traces. This is a nonempty
open set in the two real spaces, so the polynomial is identically
zero, also on their complexifications. This is the affine cone
calculation for the Segre embedding of two projective spaces.
Moon and Park \cite[Theorem~4.1]{moon} prove the absence of rank-three
quadrics for Segre varieties. Rank one and two are excluded over
$\C$ by irreducibility and linear nondegeneracy. We give a direct
restriction argument for two factors which also gives the two real
inertia bounds.

Write $E_{ij}=e_i\otimes f_j$ for the resulting real tensor basis and
$B$ for the symmetric polarization of $q$. Any two basis tensors in
the same row or column have $B$-pairing zero, since their entire span
consists of simple tensors and zero. Hence some
$B(E_{ij},E_{kl})\ne0$ has $i\ne k$ and $j\ne l$. On the rectangle
with these two rows and columns the only other possible pairing is
along the other diagonal. Evaluating $q$ at
$(e_i+e_k)\otimes(f_j+f_l)$ gives opposite coefficients, so that the
restriction in the four coordinates is
\[
 2B(E_{ij},E_{kl})\big(z_{ij}z_{kl}-z_{il}z_{kj}\big).
\]
The two disjoint products give rank four over either field and
signature $(2,2)$ over $\R$. Restriction cannot increase rank or either
real inertia index. Conversely the displayed minor, extended by
ignoring all other coordinates, vanishes on every simple tensor.
\end{proof}

\paragraph{Simultaneous scores without covariance.}
In this example \eqref{pairtest} holds even with a pure product
preparation across $A$ and $D$. For any nonzero real row $a$ on
$A=C^n$, the polynomial
$(x,y)\mapsto a(xx^*\otimes yy^*)$ in real and imaginary parts is
nonzero by spanning. The product of two such polynomials is nonzero
somewhere. Normalize the two vectors there and append any pure probe.
In contrast, for any $A=C^n$ and $D=C^k$ with $n,k\geq1$, take a
nonzero traceless observable on $H_n$ for $b$ and one on $K_k$ for
$c$, with identities on the unused parts. These rows are centered
because averaging over product unitaries gives the product of the
maximally mixed states. For every $z\in\mathcal M_{AD}$,
\eqref{sharpM} applied to $AD$ gives
$(b\otimes c)z=b(z_A)c(z_D)$. Thus \eqref{covtest} fails for every
choice of probe type, and the determinant in \eqref{dettest} with
$a=u_A$ is itself a rank-four identity.

\subsection{Covariance without simultaneous scores}\label{sharpstab}

The stabilizer example in \cite[Section~5]{orbit} exhibits covariance
on a finite orbit. We check the two tests on arbitrary registers,
including marginals formed with unrestricted auxiliaries, and establish
comparison. We use the stabilizer formalism of \cite{gottesman}. Here \eqref{covtest} holds on pure states for every nontrivial
probe, whereas \eqref{pairtest} fails even with arbitrary auxiliaries.

\paragraph{States and operations.}
On $n$ qubits label the Hermitian Pauli strings by
$v=(a,b)\in L_n=\mathbb F_2^n\oplus\mathbb F_2^n$, using
$P_v=\bigotimes_j \mathrm i^{a_jb_j}X^{a_j}Z^{b_j}$, where
$X$ exchanges the two basis vectors and $Z=\operatorname{diag}(1,-1)$.
Their labels add under multiplication up to phase. The commutation
sign is $(-1)^{[v,w]}$ for the nondegenerate alternating form
$[v,w]=a\cdot b'+b\cdot a'$ with $w=(a',b')$.
Take $n$ commuting signed strings $G_i$ with independent labels.
Their group $S$ gives a rank-one projection
\[
 p_S=\prod_{i=1}^n\frac{I+G_i}{2}
     =2^{-n}\sum_{G\in S}G ,
\]
since only the identity contributes to its trace. The label space
$L$ of $S$ satisfies $L=L^\perp$. Take the convex hull of all $p_S$
as the state space. They are exactly its pure states by rank one.

Allow finite circuits with these preparations, Clifford unitaries
(unitaries permuting the signed strings by conjugation), computational
basis measurements, discarding and finite classical control. Wire
permutations are Clifford, and tensor products of the indicated pure
states use the union of the two generator lists. To measure a Pauli
string on a pure state, including any untouched wires, either its label
is in $L$ and the outcome is certain, or the commuting subgroup of
$S$ has index two. In the latter case a nonzero projected vector is
fixed by this subgroup and the measured string with the observed sign.
These again give $n$ independent commuting generators. After a one-qubit
$Z$ measurement we may take the signed $Z$ as one generator and cancel
its $Z$ factors from the others. Dropping the measured qubit then leaves
a pure stabilizer state. Forgetting the result implements discarding.
This proves closure on arbitrary extensions, also for mixtures.

For clarity, any independent commuting list of labels extends to a
symplectic basis with the list among its first $n$ members. Pair the
first label with a vector pairing to one with it and to zero with the
other listed labels, then repeat in the orthogonal complement of this
plane. Complete the unused complement in pairs. For the resulting
signed generators $G_i$ and pairwise commuting partners $F_i$,
with labels satisfying $[g_i,f_j]=\delta_{ij}$, let $\psi$
span $p_S$ with unit norm. The unitary
\[
 |t\rangle\longmapsto F_1^{t_1}\cdots F_n^{t_n}\psi ,
 \qquad t\in\mathbb F_2^n ,
\]
has orthonormal columns by their distinct joint $G_i$ eigenvalues.
It sends $Z_i,X_i$ to $G_i,F_i$ by conjugation. Thus the Clifford
operations give pure transitivity, implement all symplectic changes of
labels and allow every nonidentity string to be measured as a single
$Z$. The basis inputs supply a distinguishable pair. Product Pauli
measurements give local tomography, and products of one-qubit Pauli
eigenprojections span the full Hermitian space. The invariant state is
maximally mixed by averaging over Pauli conjugations.

\paragraph{Comparison on a common auxiliary.}
For registers $A,B$ write their label spaces as $U,V$. A pure state
on $AB$ gives $L=L^\perp\subset U\oplus V$. Put
$J=L\cap U$, $K=L\cap V$. The first marginal determines $J$ and
all its signs, by the formula for $p_S$ and orthogonality of strings.
The projection of $L$ onto $U$ has orthogonal complement $J$, so the
projection is $J^\perp$. Likewise the other projection is $K^\perp$.
Consequently $L$ induces a symplectic isomorphism
\[
 h:J^\perp/J\longrightarrow K^\perp/K,\qquad
 [x]\longmapsto[y]\quad\text{if }(x,y)\in L .
\]
The two kernels give well-definedness and injectivity, the projections
give surjectivity, and the pairings agree by isotropy in characteristic
two.

For a second state with the same first marginal use $K',h'$.
A symplectic map on $V$ carries $K$ to $K'$ and induces $h'h^{-1}$
on the quotients. Indeed, lift a symplectic basis of the first quotient
and its prescribed image to the two orthogonal complements. Their
spans are nondegenerate. In the remaining spaces complete bases of
$K,K'$ by partners as above. Matching the resulting bases gives the
map. Its Clifford representative on $B$ matches the full label spaces,
since each is the inverse image of the corresponding graph inside the
two orthogonal complements. Any remaining ratio of signs is a character
on the common label space, trivial on $J$. It therefore factors through
the projection onto $V$. By extending the binary linear functional to
$V$ and using nondegeneracy, this character has the form
$(-1)^{[w,y]}$ on labels $(x,y)$. Conjugation by $P_w$ on $B$ corrects
the signs. This gives an actual reversible comparison.

\paragraph{The two tests.}
Expand centered rows as $b(\rho)=\sum_{v\ne0}b_v\Tr(P_v\rho)$ and
$c(\sigma)=\sum_{w\ne0}c_w\Tr(P_w\sigma)$. Choose $b_vc_w\ne0$.
Local Clifford changes take the selected strings to the first $Z$ on
each register. In those coordinates prepare
$(|00\rangle+|11\rangle)/\sqrt2$ on the selected positions and zeros
elsewhere. The pair is stabilized by $X\otimes X,Z\otimes Z$. Undoing
the changes gives a pure state $z$ on which the selected strings have
covariance one. Conjugate $z$ by the local strings $P_x,P_y$.
In the covariance of $b,c$ the contribution of each pair $v',w'$ now
has sign $(-1)^{[x,v']+[y,w']}$. Multiplying by the sign for $v,w$
and averaging uniformly over $x,y$ leaves $b_vc_w\ne0$, since every
nontrivial character sums to zero. Some conjugate thus passes
\eqref{covtest}.

In contrast, two anticommuting Pauli strings on $A$ cannot both have
nonzero expectation in any purifiable marginal. After adjoining
identities on all other registers their labels would both belong to
the same isotropic $L$, by the expansion of $p_S$. Thus
\eqref{pairtest} fails on every nontrivial $A$. The finite set of
pure states on one qubit also rules out a complex matrix state space.

\section{How many joint preparations suffice?}\label{finite}

The row choices in Theorem~\ref{main} form a continuum. For a fixed pair
$A,D$ we can choose the preparations before seeing the rows. A list
\emph{witnesses} a test if every admissible choice of its rows gives a
nonzero value on at least one member. For the two tests
\eqref{covtest} and \eqref{pairtest} we require one list, but the two
witnesses may be different members.

For covariance on two copies, selecting a basis of the span of the
covariance matrices gives an upper bound of $(n-1)^2$ inputs
\cite[Section~1.2]{orbit}. Here the point is to attain the projective
dimension bounds with \emph{pure} preparations, using one list for
both tests in the split case. The general dimension method is familiar
from generalized phase retrieval \cite[Theorems~3.2 and~3.6]{wang}.
For a pair of projective spaces the lower bound is equivalently the
dimension bound for subspaces containing no product vector
\cite[Theorem~1.5]{partha}.

\Needspace{16\baselineskip}
\begin{theorem}[Minimum list lengths]\label{count}
Suppose $A,D$ have the usual complex quantum state spaces and tensor
product. Put $n=\dim_{\R}V_A>1$ and $m=\dim_{\R}V_D>1$.
Allow complex linear combinations of the real rows, imposing independence
over $\C$ and retaining the centering requirements of each test.
The minimum numbers of pure joint preparations are
\begin{align*}
 N_{\rm det}   &=2n+m-5
     &&\text{for \eqref{dettest}},\\
 N_{\rm split} &=\max\{2n-3,n+m-3\}
     &&\text{for \eqref{covtest} and \eqref{pairtest} together}.
\end{align*}
At either length the successful lists form an open dense set of full
measure among lists of pure states. Allowing mixed joint states does
not lower these complex minima. Both lengths are upper bounds for real
rows, and $N_{\rm split}$ is the real minimum whenever $n\ge m$.
\end{theorem}

\begin{proof}
Write $E_A$ and $E_D$ for the complexified row spaces and $E_A^0,E_D^0$
for their centered subspaces. A probe row modulo the unit has a unique
centered representative. Each fixed preparation $z$ defines a linear
functional of the tensor
\[
                 (a\wedge b)\otimes [c]
       \ \in\ \bigwedge\nolimits^2 E_A\otimes (E_D/\C u_D)
\]
by evaluation of $L_{a,b,c}(z)$. Indeed the expression is alternating in
$a,b$, linear in $c$ and unchanged on adding a multiple of $u_D$ to $c$.
Scaling this tensor by a nonzero number does not affect vanishing.

The projective parameter space is thus
$\operatorname{Gr}(2,E_A)\times\mathbb P(E_D/\C u_D)$ with the
Pl\"ucker embedding on the first factor and the Segre embedding on
the product. Its dimension is $2(n-2)+m-2$. In a chart of the
Grassmannian, two pivot columns of a two-row matrix form the identity,
leaving $2(n-2)$ free entries. For the other two tests the respective
parameter spaces, also in their Segre embeddings, are
\[
  \mathbb P(E_A^0)\times\mathbb P(E_D^0),\qquad
  \mathbb P(E_A^0)\times\mathbb P(E_A^0).
\]
Their dimensions are $n+m-4$ and $2n-4$. In each case the expression
is bilinear in the two rows, hence linear in their tensor. In particular
the last parameter space includes proportional nonzero scores.

For a parameter variety of dimension $d$, each preparation either
imposes one hyperplane or imposes no restriction on the parameters
where the test vanishes. By the projective dimension theorem
\cite[Ch.~I, Theorem~7.2]{hart35}, at most $d$ such conditions still
leave a point over $\C$. This proves the lower bounds for arbitrary
preparations.

By Lemma~\ref{purewit} each parameter admits a pure preparation giving
a nonzero value, including for complex scores.

Here and below, the vanishing set of a test that is nonzero somewhere
on pure states has measure zero. In an affine chart of pure rays,
substitution of the normalized projector $vv^*/(v^*v)$ and clearing
denominators gives a polynomial in real coordinates. Each chart is
dense, so at least one real or imaginary part is a nonzero polynomial.
The assertion follows from the zero-set bound for real polynomials.

After any fixed prefix of the list, take the parameter varieties still
left by the vanishing conditions. Choose one point of each of their
finitely many irreducible components. Almost every next pure state
gives a nonzero test at every chosen point. The new hyperplanes then
lower the dimension of every surviving component by at least one and
remove all isolated points. This works simultaneously for the two
varieties in the split test. Iteration gives emptiness after the stated
numbers of steps. More explicitly, the failure event for a full list is
closed by compactness of the projective parameter spaces. Induction on
the largest remaining dimension and Fubini's theorem give measure zero
for this event under independent sampling from smooth positive densities.
The complement is therefore open and dense.

Finally the real lower bound uses the complement property from phase
retrieval \cite{phase}. Any list of at most $2n-4$ states can be partitioned into two
parts of size at most $n-2$. On each part some nonzero centered real
row vanishes on all first marginals, since the space of such rows
has dimension $n-1$. These two rows defeat \eqref{pairtest} on the
entire list. For $n\ge m$ this gives the matching lower bound.
\end{proof}

\begin{corollary}[Finite preparation lists]\label{finitelists}
In Theorem~\ref{main}, condition~\ref{item:probe} can equivalently
require, for each nontrivial tested $A$, a list of at most $2n+m-5$
pure states of $AD$ witnessing every determinant. In
condition~\ref{item:split} one can likewise require a common pure list
of at most $\max\{2n-3,n+m-3\}$ states. Here $n=\dim V_A$ and $m=\dim V_D$.
\end{corollary}
\begin{proof}
Either finite requirement implies the corresponding unrestricted test
and hence the matrix description. Conversely Theorem~\ref{count}
supplies such lists in matrix coordinates.
\end{proof}

For a qubit and a qubit probe, $n=m=4$. Seven pure preparations
suffice and are necessary for the determinant with complex rows.
The split tests require five, for real as well as complex rows.
These counts concern distinct joint inputs for one ordered pair of
types. They place no bound on the number of measurement settings,
repetitions or system types required.

\subsection{Explicit lists by polynomial interpolation}

For mixed inputs we realize a tangent-line construction for the
rational normal curve \cite[Theorem~20]{tangent} and a polynomial
interpolation construction of the kind used in
\cite[Proposition~1.3]{partha}. The states must remain positive,
with prescribed marginal and correlation terms. Choose bases $(e_i)_{i=1}^{n-1}$ of $\ker u_A$ and
$(d_j)_{j=1}^{m-1}$ of $\ker u_D$, and full-rank states $v_0,s_0$.
For $0\le t\le1$ put
\[
 v(t)=v_0+\delta\sum_{i=1}^{n-1} t^i e_i,\qquad
 w(t)=\sum_{j=1}^{m-1}t^{j-1}d_j,\qquad
 z(t)=v(t)\otimes s_0+\eta v'(t)\otimes w(t).
\]
The marginals are $v(t),s_0$ because both factors of the perturbation
have trace zero. For sufficiently small $\delta>0$ and then sufficiently
small $\eta>0$ the matrices are positive definite uniformly on the compact
interval. Every such state admits a spectral purification on a copy.

Let $p(t)=a(v(t))$ and $q(t)=b(v(t))$. The coefficient vectors of $v(t)$
form a basis, so $p,q$ are independent. Direct substitution gives
\[
             L_{a,b,c}(z(t))=\eta\,c(w(t))(p q'-q p')(t).
\]
The Wronskian is nonzero since $q/p$ is nonconstant in characteristic
zero. Its degree is at most $2n-4$, since the possible term of degree
$2n-3$ cancels. The probe factor is nonzero of degree at most $m-2$.
The product has degree at most $N_{\rm det}-1$. Any $N_{\rm det}$
distinct nodes therefore work for every admissible triple.

For the split tests let $m_A$ be the invariant state of $A$, and use
\[
 h(t)=\sum_{i=1}^{n-1}t^{i-1}e_i,\qquad
 v(t)=m_A+\delta h(t),\qquad
 z(t)=v(t)\otimes s_0+\eta h(t)\otimes w(t).
\]
The same positivity argument applies since $m_A$ has full rank.
The covariance is $\eta b(h(t))c(w(t))$ and the product of scores
is $\delta^2 a(h(t))b(h(t))$. Centering makes every indicated
polynomial factor nonzero for the allowed rows. The two degrees are
at most $n+m-4$ and $2n-4$, respectively, so a single set of
$N_{\rm split}$ distinct nodes works.

\subsection{Holding the probe marginal fixed}\label{fixedmarg}

A fixed probe type does not prescribe the state received by the probe.
We can now specify exactly when a single probe density matrix $s$
works for an entire list of pure inputs. The following statement is
in the matrix description, after reconstruction. It concerns the
availability of the states, without requiring that the unitaries
used to parametrize them be actual transformations.

\begin{theorem}[One prescribed probe marginal]\label{common}
Let $d=\dim\HH_A\ge2$ and $e=\dim\HH_D\ge2$ in the setting of Theorem~\ref{count}. Restrict the list to
pure states of $AD$ with the same marginal $s$ on $D$.
For either real or complex scores, the exact conditions for a
witnessing list to exist are
\[
\begin{array}{ll}
 \text{determinant test} & s>0,\quad d>e,\\[2pt]
 \text{both split tests} & s>0,\quad
           \big[d>e\ \text{or}\ (d=e\ \text{and}\ s\ne I_e/e)\big].
\end{array}
\]
Here $s>0$ means positive definite and is required in both alternatives
of the second line. Whenever feasible, the complex minima of
Theorem~\ref{count} are unchanged. At those lengths almost every list
under independent Haar rotations on $A$ succeeds. The split minimum
is also sharp for real scores.
\end{theorem}
\begin{proof}
If $s$ has a kernel, the projection onto that kernel is a nonconstant
probe score with zero correlation against every first-system score.
Subtracting a constant gives a nonzero centered score with zero
covariance. The determinant also vanishes with the original projection.
A full-rank $s$ requires $d\ge e$ by Schmidt rank.

Assume henceforth $s>0$ and $d\ge e$. Use the trace pairing for
all rows. The invariant states in matrix coordinates are maximally
mixed by the centroid property, so centered rows correspond to
traceless matrices. Fix an eigenbasis for $s$ and let $J:\C^e\to\C^d$ be the standard
inclusion. All allowed vectors are the images of
$\sum_i\sqrt{s_i}\,J|i\rangle\otimes|i\rangle$ under $U\otimes I$
for $U\in\mathrm U(d)$. For the score $c(\sigma)=\Tr(C\sigma)$ put
\[
 R=JsJ^*,\qquad M=J\sqrt{s}\,C^{\mathsf T}\sqrt{s}\,J^*,
 \qquad K=M-\Tr(M)R .
\]
The two rows of the determinant evaluate the first-system scores on
$URU^*$ and $UMU^*$, respectively. The covariance with a row $b$ is
$b(UKU^*)$. Full rank makes $K$ nonzero and traceless for every
nonscalar $C$. The role of full Schmidt rank in determining a map
from a bipartite input is related to the faithfulness criterion
of \cite{faithful}.

The complex span of the conjugacy orbit of any nonzero traceless
matrix is all of $\mathfrak{sl}_d(\C)$. Differentiation gives invariance
under commutators with skew-Hermitian matrices, hence with their complex
span, and the Lie algebra is simple. Thus every required covariance
is nonzero somewhere. For the score product apply the same argument
to $R-I_d/d$. If nonzero, each centered nonzero row is nonzero on
an open dense set of rotations, so two such rows are simultaneously
nonzero somewhere. If $R=I_d/d$ the product test fails.
This gives exactly the split criterion.

When $d=e$, a scalar $s$ makes the first determinant row zero for
centered scores. For nonscalar invertible $s$, take
$C^{\mathsf T}=I_e-s^{-1}/d$. Then $M=R-I_d/d$. Any two independent
centered real first-system scores give equal rows for every $U$.
This proves the further obstruction to the determinant test.

\smallskip\noindent\emph{The extra dimension.}
Assume $d>e$ and $s>0$. Represent the two independent first-system
rows by matrices $P,Q$ under trace pairing over $\C$, with $P$
nonscalar after interchanging them if necessary. Suppose the determinant
vanishes identically for some nonscalar $C$. Replacing the two
conjugations by $gRg^{-1},gMg^{-1}$ preserves this identity for all
$g\in\mathrm{GL}_d(\C)$. Indeed for a real basis $(H_j)$ of Hermitian
matrices, substitute $g=\prod_j\exp(\mathrm i t_jH_j)$. Successive
one-variable continuation gives the identity for complex $t_j$.
The derivative of this parametrization at zero is a complex isomorphism, so the identity
holds on an open set and hence everywhere by clearing denominators.

Let $E=\im J$, and choose a nonzero covector $\beta$ annihilating $E$.
There is $x\in E$ for which $Rx,Mx$ are independent. Otherwise
$M|_E(R|_E)^{-1}$ would preserve every line and be scalar, contrary
to the choice of $C$. Substitute $g=h(I+t x\beta)$ for arbitrary
invertible $h$. Since $\beta x=0$ and $\beta R=\beta M=0$, the two
conjugates are affine in $t$, with linear terms $-u\varphi,-v\varphi$
where $u=hRx$, $v=hMx$, $\varphi=\beta h^{-1}$. Here $(I+t x\beta)^{-1}=I-t x\beta$.
The quadratic
coefficient of the determinant gives
\[
       (\varphi P u)(\varphi Q v)-(\varphi Q u)(\varphi P v)=0 .
\]
Every nonzero $\varphi$ and every independent pair $u,v\in\ker\varphi$
occur. Extend $Rx,Mx$ and $u,v$ to bases of the two kernels and match
vectors of covector value one. Thus $\varphi,\varphi P,\varphi Q$
are dependent for every $\varphi$. Transposing $P,Q,R,M$ and replacing
$g$ by $g^{-\mathsf T}$ preserves the trace identities. The transposed
matrices $R^{\mathsf T},M^{\mathsf T}$ are still supported on the
first $e$ coordinates with the same invertibility and nonproportionality
properties. The argument therefore gives dependence of $z,Pz,Qz$
for every column $z$ as well.

We give the short two-sided argument for this instance of local linear
dependence, for which a general classification is available
\cite[Theorem~3.1]{lld}. For $z,Pz$ independent write
$Qz=\alpha_zPz+\delta_z z$. For a generic pair $z,w$, both $Pz$
and $Pw$ lie outside $\lin(z,w)$. Indeed independence of $z,w,Pz$
defines a nonempty Zariski open set since $P$ is nonscalar and $d\ge3$.
The same holds with $z,w$ exchanged, so the two sets intersect because the ambient space is irreducible.
Choose $\varphi$ annihilating $z,w$ but neither $Pz$ nor $Pw$.
The dependence of the three covectors now gives
\[
 \alpha_z=\frac{\varphi Qz}{\varphi Pz}
          =\frac{\varphi Qw}{\varphi Pw}=\alpha_w .
\]
Fix one such $z$ and vary $w$ on the nonempty open set of allowed
partners. The minors expressing dependence of $(Q-\alpha_zP)w$ and
$w$ then vanish for every $w$. Hence $Q=\alpha_zP+\delta I$ with
$\delta\ne0$ by independence. The original determinant is now
$-\delta\Tr(PUKU^*)$, which is nonzero for some $U$ by the orbit
span already proved. This contradiction proves sufficiency.

For any fixed parameters the successful rotations have full Haar
measure whenever the test is nonzero somewhere. This follows by
real analyticity on the connected unitary group
\cite{analytic}, applied to the absolute square in local charts.
The successive dimension argument in Theorem~\ref{count} therefore
works on this orbit without changing the lengths. All lower bounds
remain in force, including the real split bound since $d\ge e$.
\end{proof}

\begin{corollary}[A common invariant probe state]\label{fixedmean}
In either probe criterion of Theorem~\ref{main} one can require
pure witnessing lists of the lengths in Theorem~\ref{count} with
$z_D=m_D$ for every input, provided the cofinal family may be chosen.
\end{corollary}
\begin{proof}
Such lists imply the original tests. Conversely, in matrix coordinates
$m_D=I_e/e$ by the centroid property. For each type $X$ take $A=XD^2$.
These types form a cofinal family with $d\ge e^2>e$. Apply
Theorem~\ref{common} to each pair. In particular the freedom to choose
the family matters for the determinant when $A=D$.
\end{proof}

\subsection{Five pure two-qubit inputs with a uniform margin}

\begin{proposition}[Uniform margins]\label{fivepure}
Let $\sigma_1,\sigma_2,\sigma_3$ be the Pauli matrices $X,Y,Z$.
Use the five projectors onto the vectors
\[
 (U_q\otimes I)\frac{2|00\rangle+|11\rangle}{\sqrt{5}},
 \qquad U_q=\frac{q_0 I-\mathrm i\sum_{k=1}^3 q_k\sigma_k}{\|q\|_2},
 \qquad
 q\ \text{a row of}\quad
 \begin{pmatrix}
   1&0&0&0\\
   0&2&1&-1\\
   2&-2&-1&0\\
   0&1&2&2\\
   0&2&-1&1
 \end{pmatrix}.
\]
Represent each centered row by the vector of coefficients of its
Pauli observable and normalize this vector to Euclidean norm one.
For any such rows, even with complex coefficients, the maximum
absolute covariance in \eqref{covtest} exceeds $1/52$. The maximum
absolute product in \eqref{pairtest} exceeds $1/100$.
\end{proposition}

\begin{proof}
For $q=(q_0,v)$ the Bloch rotation of $U_q$ is
\[
 R_q x=\frac{(q_0^2-\|v\|^2)x+2v(v^{\mathsf T}x)+2q_0(v\times x)}
                 {\|q\|^2}.
\]
Write $R_j$ for the five rotations in order and $e_3=(0,0,1)^{\mathsf T}$.
The initial state has both Bloch vectors equal to $3e_3/5$ and joint
Pauli expectations $\operatorname{diag}(4/5,-4/5,1)$. Subtracting the
outer product of the marginal vectors and then rotating gives the
first marginal vector and covariance matrix
\[
             \tfrac35 R_j e_3,\qquad R_j T,\qquad
             T=\operatorname{diag}(4/5,-4/5,16/25).
\]
Row evaluation uses transpose, without complex conjugation. Norms
use absolute squares.

For a triple $J$ of distinct indices set $B_J=(R_j e_3)_{j\in J}$
with the vectors as columns. Let $m_\ell(x)$ list the ordinary
monomials of degree $\ell$ in three variables once each. Form the
$30\times30$ matrix $C$ whose columns are the coefficients of
$x^\alpha x^{\mathsf T}R_j y$ in $m_3(x)\otimes y$, for $|\alpha|=2$
and $1\le j\le5$. Explicitly,
\[
      C_{(\gamma,t),(j,\alpha)}
        =\sum_{i:\,\gamma=\alpha+e_i}(R_j)_{it},
\]
where $e_i$ here denotes a coordinate vector of $\R^3$.
Up to ordering the factors this is the boundary-format map for a
$5\times3\times3$ tensor \cite[Theorem~3.1]{dionisi}. We need a
bound on the inverse for these rotations. Rational elimination gives
\[
  \max_{|J|=3}\|B_J^{-1}\|_{\rm F}^2=\frac{829}{72}<12,
  \qquad
  \|C^{-1}\|_{\rm F}^2=\frac{9404399793566839}{87050317939200}<109 .
\]
These computations use only the displayed rotations and the coefficient
rule above. In each case $\|M^{-1}\|_{\rm F}^2$ can be evaluated as
$\Tr((M^{\mathsf T}M)^{-1})$.

For a unit vector $x\in\C^3$, every triple satisfies
$\|B_J^{\mathsf T}x\|>1/\sqrt{12}$. Hence at most two indices have
$|x^{\mathsf T}R_j e_3|\le1/6$. Two unit rows each have at least three
good indices among five, so some index works for both. This gives a
product strictly larger in modulus than $(3/5)^2/36=1/100$.

For covariance, the coefficient identity gives
\[
  \|m_2(x)\|^2\sum_{j=1}^5 |x^{\mathsf T}R_j y|^2
    =\|C^{\mathsf T}(m_3(x)\otimes y)\|^2
    \ge \frac{\|m_3(x)\|^2\|y\|^2}{109}.
\]
For unit $x$, let $E_2,E_3$ denote the elementary symmetric
polynomials of degrees two and three in the three numbers $|x_i|^2$.
Their arguments sum to one. Thus
$\|m_2(x)\|^2=1-E_2$ and $\|m_3(x)\|^2=1-2E_2+E_3$.
Since $E_2\le1/3$ we have
\[
   2\|m_3(x)\|^2-\|m_2(x)\|^2=1-3E_2+2E_3\ge0 .
\]
Taking $y=T c$ for a unit probe coefficient vector $c$ gives
\[
    \max_j |x^{\mathsf T}R_j T c|
       \ge \frac{16}{25\sqrt{10\cdot109}}>\frac1{52}.
\]
\end{proof}

The probe marginal is $s=\operatorname{diag}(4/5,1/5)$ throughout.
In the proof of Theorem~\ref{common} the obstructing probe observable
is $C=\operatorname{diag}(3/8,-3/2)$. On every pure state with
this marginal it gives identical determinant rows for centered
first-system scores. In particular the five states certify exactly
the two separate tests considered here.

\paragraph{Errors in individual Pauli expectations.}
For each of the five inputs suppose each of the six local and nine
joint Pauli expectations has absolute error at most $\delta$.
For real unit coefficient vectors the induced errors in local and
joint scores are at most $\sqrt3\,\delta$ and $3\delta$, respectively,
by Cauchy--Schwarz. Since the true local scores lie in $[-1,1]$,
the errors in their product and in the covariance are bounded by
\[
       2\sqrt3\,\delta+3\delta^2,\qquad
       (3+2\sqrt3)\delta+3\delta^2 ,
\]
respectively. At $\delta=1/400$ these are below $1/100$ and $1/52$.
Thus the measured table still witnesses both tests. This is a
deterministic bound on readout error. It presumes the stated inputs
and does not certify source purity or dynamical symmetry.

\section{What the threshold determines}\label{limits}

The rank bound concerns an identity on the \emph{whole} set of purifiable
marginals. The two-sector example shows why products of two pairs of
coordinates matter. A pair of independent matrix factors admits a
nonzero minor, even though no identity of smaller rank can detect their
separation. The stabilizer example isolates a different obstruction.
Every covariance direction is visible, but two incompatible scores
can have disjoint support on all purifiable marginals. Requiring a witness
for every admissible determinant excludes both mechanisms.

The transitivity hypothesis matters even for the strongest version
of the rank test. The disk theories of \cite[Theorem~1]{disk} have
dense purifiable marginals and ordinary comparison, yet fail matrix
reconstruction. Continuity and homogeneity rule out every nonzero
homogeneous quadratic identity in those examples.

Theorem~\ref{count} makes the quantifiers over scores finite on the
preparation side for each tested pair. The number of repetitions used to
estimate a score and the requirement to cover the system types are
separate issues. In particular the five two-qubit preparations certify
the two score tests on that pair. Inferring the structure of a whole
family by Theorem~\ref{main} requires the stated cofinality and symmetry
hypotheses.

A full closed rescaled cone does not by itself give every actual
instrument.
Consider the circuit model of \cite[Section~5]{orbit} with arbitrary
qubit-register preparations, countable dense unitary groups compatible
with placement and permutations, computational measurements, discards,
classical control and finite randomization. This model satisfies the
standing assumptions. Conjugating readouts by dense unitaries gives
spanning effects, and all density matrices have pure extensions.
Yet exact one-qubit unitary channels form a countable set.
Indeed any independent classical random choices can be fixed in advance,
since extremality forces each positive-weight strategy to implement the
same unitary. For a fixed finite circuit layout every variable preparation,
including those in conditional branches, can be provided as a program
before the circuit starts. The resulting deterministic processor implements
only finitely many different unitary channels. Pure programs for distinct
unitaries must be orthogonal by \cite{nc}, and a mixed program for a
unitary can be replaced by a pure component. There are only countably
many layouts. Thus the comparison hypothesis in
Corollary~\ref{ops} has genuine operational content.

\section*{Reproducibility}
All arithmetic for Proposition~\ref{fivepure} is rational. The source
contains a verification script after the end of the document. Remove
the initial comment marker and one space from each line between
\texttt{BEGIN CHECKS} and \texttt{END CHECKS}, then run the resulting
code with Python~3 and SymPy. It verifies the projectors, their Pauli
moments, the equal-row obstruction, both inverse-norm calculations,
and the numerical margin and error inequalities.

\paragraph{AI use disclosure.}
ChatGPT (OpenAI) assisted with mathematical arguments, examples,
literature searches, drafting, verification code and \LaTeX{} preparation.

\begingroup
\small
\raggedright

\endgroup
\end{document}